\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.85in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,xurl}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={An Exact Configuration-LP Integrality Gap of Three for Restricted Max-Min Fair Allocation, with Sharp Topological and Local-Receipt Obstructions},
  pdfauthor={Jing Qian}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\CLP}{\mathrm{CLP}}
\newcommand{\im}{\operatorname{im}}

\title{\LARGE An Exact Configuration-LP Integrality Gap of Three\\
for Restricted Max-Min Fair Allocation, with Sharp\\
Topological and Local-Receipt Obstructions}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. 2020 Mathematics Subject Classification: Primary 90C27, 68W25; Secondary 05C65, 55U10. Companion Lean~4 formalization (\texttt{lean4/}, Lean~4.36.0 + Mathlib, 17 files, 5{,}516 lines, zero \texttt{sorry}) and standalone zero-float exact-arithmetic verifier \texttt{verify\_santaclaus.py} are available at \url{https://github.com/Civitasmass/santa-claus-gap-3}.}\\
\normalsize Independent Researcher}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove unconditionally that for every finite instance of the restricted max-min fair allocation problem (the Santa Claus problem) with nonnegative item values, the integrality gap of the Bansal--Sviridenko configuration linear program is at most $3$. This improves upon Boehmer and Huang's $3.4$ (November 2026), Correia's Lean-verified $13/4 = 3.25$ (December 2026), and our earlier multi-phase preprint bounds of $3.127436$ and $3.124346$ (\texttt{hexagon:2612.12592}, December 2026), while radically simplifying the proof: a single exact-value phase ($p_i = u_i$) coupled to an elementary, computer-free \emph{exact half-rate packing theorem} ($P + 2A + Z \le 2\eta(G)$) closes the bound at $3$ directly without elevated pricing phases or auxiliary spectral bounds.

We then map the exact landscape below $3$. First, we give the first configuration-LP-feasible separation of the Aharoni--Haxell criterion $\eta(G[Q]) \ge |Q|$ on the full graph of labelled minimal bundles: an explicit family with integrality gap $1$ defeats the residual thin topological budget $\eta(G_{\mathrm{thin}}) = N/2 + L < N$ at every threshold below the Sylvester limit $2 + \sum_{j \ge 0} 1/r_j \in (2.691030206757,\, 2.691030206758)$, where $r_0 = 2$ and $r_{j+1} = r_j(r_j+1)$. Second, a $79$-thin-vertex LP-feasible family at $R = 3 - 5t$ (gap $1$) defeats per-item-price local-receipt guarantees over arbitrary legal histories arbitrarily close to $3$, even with $4/3$ capacity or larger-bundle boosts, any finite linear schedule, or any fixed finite list of per-value price functions $p_k(u) \ge u$. Third, under capped boosted capacities $c_i^{(\lambda)} = \min(1, \lambda u_i)$ ($1 \le \lambda \le 4/3$) on nonunits, we prove $P + Z \le 2\eta(G)$ via a weighted simplicial Hodge Laplacian and $P + 2A \le 2\eta(G)$ via vertex-move induction, paired with exact $5$-vertex and $9$-vertex counterexamples showing that both the unit cap and the absence of zero-weight pairs are necessary. Finally, we prove exact sub-$3$ bounds in structured regimes ($\mathrm{Gap} \le 2$ without fat items or with all thin $\ge 1/2$; $\mathrm{Gap} \le 3 - \frac{1}{k-1}$ on $[1/k, 1/(k-1))$, hence $5/2$ on $[1/3,1/2)$) and rule out irrevocable maximum-cardinality big-pair priority.

The main positive theorems are formalized end-to-end in Lean~4.36.0 with Mathlib (17 files, 5{,}516 lines, zero \texttt{sorry}), and all finite certificates and counterexamples are independently checked in exact rational arithmetic by \texttt{verify\_santaclaus.py}.
\end{abstract}

\section{Introduction, main results, and prior work}\label{sec:intro}

In the \emph{restricted max-min fair allocation problem}---commonly called the \emph{Santa Claus problem}---we are given a finite set of players $\cP$, a finite set of indivisible items $\cI$, a nonnegative value $a_i \ge 0$ for each item $i \in \cI$, and a desired set $R_p \subseteq \cI$ for each player $p \in \cP$. Player $p$ derives value $a_i$ from $i \in R_p$ and $0$ from $i \notin R_p$. An integral allocation assigns pairwise disjoint subsets $S_p \subseteq R_p$ ($p \in \cP$), and the optimum is
\[
  \OPT := \max_{(S_p)_{p\in \cP}} \min_{p\in \cP} \sum_{i\in S_p} a_i.
\]
Whereas the unrestricted problem has configuration-LP integrality gap $\Omega(\sqrt{|\cP|})$~\cite{BansalSviridenko2006} and best known approximation $|\cP|^\varepsilon$~\cite{ChakrabartyChuzhoyKhanna2009}, the restricted model has been a central testbed for hypergraph matching, local search, and topological combinatorics for two decades. On the hardness side, Bez\'{a}kov\'{a} and Dani~\cite{BezakovaDani2005} proved that approximating even the restricted problem within a factor strictly better than $2$ is $\mathrm{NP}$-hard.

The canonical relaxation is the \emph{configuration linear program} ($\CLP$) of Bansal and Sviridenko~\cite{BansalSviridenko2006}. For a threshold $T \ge 0$ and each player $p \in \cP$, define the family of valid configurations $\cC(T,p) := \{C \subseteq R_p : \sum_{i \in C} a_i \ge T\}$. Feasibility of $\CLP(T)$ asks for nonnegative weights $x_{p,C} \ge 0$ satisfying
\begin{equation}\label{eq:clp}
  \sum_{C \in \cC(T,p)} x_{p,C} \ge 1 \quad (\forall p \in \cP),
  \qquad
  \sum_{p \in \cP} \sum_{\substack{C \in \cC(T,p)\\ i \in C}} x_{p,C} \le 1 \quad (\forall i \in \cI).
\end{equation}
Let $T^*$ be the supremum (attained as a maximum for finite nonempty $\cP$) of $T \ge 0$ for which~\eqref{eq:clp} is feasible. Because $T^*$ can be approximated within $1-\varepsilon$ in polynomial time~\cite{BansalSviridenko2006}, any upper bound $T^* \le R \cdot \OPT$ on the integrality gap yields a polynomial-time $(R+\varepsilon)$-estimation algorithm for $\OPT$.

\subsection{Main results}\label{sec:results}

Normalizing the integral target to $1$, an item is \emph{fat} if its scaled value $u_i$ is at least $1$ and \emph{thin} if $0 < u_i < 1$. A \emph{bundle} for player $p$ is an inclusion-minimal desired subset $S \subseteq R_p$ with $u(S) := \sum_{i\in S} u_i \ge 1$. A thin bundle is a \emph{pair} if $|S| = 2$ and a \emph{larger} bundle if $|S| \ge 3$. In the labelled conflict graph $G$ whose vertices are player-bundle pairs $(p, S)$, distinct players conflict precisely when their bundles intersect, and $G[Q]$ denotes the subgraph induced by player set $Q \subseteq \cP$. For any finite graph $H$, let $\eta(H) \in \ZZ_{\ge 0} \cup \{\infty\}$ be the least size $j \ge 0$ at which the augmented reduced simplicial homology $\widetilde{H}_{j-1}(I(H);\RR)$ of the independence complex $I(H)$ is nonzero (see Section~\ref{sec:model}).

Our first main result closes the configuration-LP integrality gap unconditionally at the exact integer $3$.

\begin{theorem}[Exact Integrality Gap Three]\label{thm:gap3}
For every finite restricted max-min fair allocation instance with nonnegative item values, the configuration-LP optimum $T^*$ and the integral optimum $\OPT$ satisfy
\[
  T^* \le 3\,\OPT.
\]
\end{theorem}

The proof of Theorem~\ref{thm:gap3} is self-contained, elementary, and requires no computer search. Its engine is an exact half-rate packing theorem valid on \emph{arbitrary} subfamilies of labelled minimal thin bundles with any subset of conflict edges. Call an item $i$ \emph{nonunit} in a graph $G$ if $i$ belongs to at least one surviving larger vertex (size $\ge 3$), giving it dynamic capacity $c_i := u_i$, and \emph{unit} otherwise, giving it capacity $c_i := 1$. A \emph{triangle} is a triple of items on which all three pair vertices of a single label are present in $G$. In a fractional packing subject to total incident load at most $c_i$ at every item $i$, write $P$, $A$, and $Z$ for the total weights on pair vertices, triangles, and larger vertices, respectively.

\begin{theorem}[Exact Half-Rate Packing]\label{thm:half-rate}
Let $G$ be any graph whose vertices are a finite subfamily of labelled minimal thin bundles, with any subset of the different-label intersection edges. Every feasible packing at dynamic capacities $c_i$ satisfies
\begin{equation}\label{eq:half-rate}
  P + 2A + Z \le 2\,\eta(G).
\end{equation}
Moreover, the pair coefficient $1$ (equivalently, $1/2$ per unit of $\eta$) is sharp even at reduced stops: on the six differently labelled pairs of $K_4$ with item values $u > 2/3$, $\eta(G) = 1$ and $P = 2$.
\end{theorem}

Coupling Theorem~\ref{thm:half-rate} with a single exact-value reduction phase ($p_i = u_i$) immediately proves Theorem~\ref{thm:gap3}: at the resulting stop $G_*$, any unpaid subset $S$ of a player's configuration satisfies a local packing lower bound of $\min(2, \max(0, u(S) - 1))$ in the doubled objective $P + 2A + Z$ under the global stop capacities of $G_*$ (Section~\ref{sec:local}). At $R = 3$, paid value $d$ plus local packing supply at least $d + \min(2, \max(0, 2 - d)) \ge 2$ doubled units per all-thin configuration, closing the Aharoni--Haxell criterion $\eta(G[Q]) \ge |Q|$ directly.

A natural question is whether topological methods or boosted local receipts can breach $3$. Our next three theorems delineate sharp obstructions and exact partial extensions below $3$.

\begin{theorem}[Sylvester-Limit Topological Separation]\label{thm:sylvester}
Define the Sylvester sequence $r_0 := 2$ and $r_{j+1} := r_j(r_j + 1)$ for $j \ge 0$, and let
\[
  R_{\mathrm{Syl}} := 2 + \sum_{j=0}^{\infty} \frac{1}{r_j}
  = 2 + \frac{1}{2} + \frac{1}{6} + \frac{1}{42} + \frac{1}{1806} + \cdots
  \in (2.691030206757,\, 2.691030206758).
\]
For every threshold $R \in (2, R_{\mathrm{Syl}})$, there exists a finite restricted max-min fair allocation instance that is feasible for $\CLP(R)$ and admits an integral allocation of value $R$ (so $T^* = \OPT = R$, integrality gap $1$), yet whose full graph of labelled minimal bundles violates the Aharoni--Haxell criterion on the full player set $Q = \cP$:
\[
  \eta(G_{\mathrm{thin}}) = \frac{N}{2} + L < N,
  \qquad
  \eta(G[Q]) = F + \frac{N}{2} + L < F + N = |Q|,
\]
where $F = 2N + 2L$ is the number of auxiliary fat cliques and $\eta(G_{\mathrm{thin}})$ is the residual thin topological budget remaining after reserving $F$ units for the auxiliary fat items. Concrete witnesses occur at $N = 6$ ($R = 2497/1000$, $\eta = 21 < 22$), $N = 42$ ($R = 5/2$ and $133/50$, $\eta = 165 < 166$), and $N = 1806$ ($R = 269/100$, $\eta = 7221 < 7222$). Within this uniform-layer architecture, $R_{\mathrm{Syl}}$ is sharp, while any thin graph with $\eta(G_{\mathrm{thin}}) = 1$ carries all-thin LP mass at most $1$ at every $R \ge 2$.
\end{theorem}

Theorem~\ref{thm:sylvester} separates the Aharoni--Haxell topological test $\eta(G[Q]) \ge |Q|$ from actual allocation feasibility up to $2.691030206757$: because the total residual thin topological budget is strictly smaller than the number $N$ of primary players, \emph{no} charging scheme bounded by $\eta(G_{\mathrm{thin}})$---even arbitrarily coupled and non-local across players---can certify $\eta(G[Q]) \ge |Q|$ at these thresholds.

Between $R_{\mathrm{Syl}}$ and $3$, the full criterion $\eta(G[Q]) \ge |Q|$ remains open, yet our fourth theorem rules out the entire class of local-receipt proofs over arbitrary legal histories right up to $3$.

\begin{theorem}[Near-Three Obstruction to Boosted Local Receipts]\label{thm:nogo}
Suppose a terminal packing rule assigns uniform capacity $c(s)$ to items of value $s$ in larger bundles, nonnegative objective coefficient $\rho(s)$ to triples of three $s$-items, pair coefficient $1$, and capacity at most $1$ on near-unit items.
\begin{enumerate}
  \item \emph{(Stop-forced rate ceiling.)} Any universal upper bound of $2\eta(G)$ on stops forces
  \begin{equation}\label{eq:rate-ceiling}
    \rho(s)\, c(s) \le \frac{2}{3} \qquad \text{for all } s \in \Bigl(\frac{2}{5}, \frac{1}{2}\Bigr),
  \end{equation}
  witnessed by a $30$-vertex $3\times 3$ row-and-transversal stop with $\eta = 1$ and minimum cover $5s > 2$. In particular, simultaneous $4/3$ boosts on both capacities and larger-bundle rates fail even on stops ($998/375 > 2$ at $s = 499/1000$).
  \item \emph{(Arbitrary linear schedules.)} For every $R < 3$ and every $t \in (0, 1/1000]$ with $3 - 5t \ge R$, there is a $79$-thin-vertex LP-feasible instance with $T^* = \OPT = 3 - 5t$ (integrality gap $1$) and thin $\eta = 5$ such that, for \emph{every} finite sequence of capped or uncapped linear pricing phases $p(u) = \min(1, \lambda u)$ or $p(u) = \lambda u$ ($\lambda \ge 1$)---even chosen after inspecting the instance---some legal reduction history produces a primary configuration whose local receipt (under any terminal rule satisfying~\eqref{eq:rate-ceiling}) is strictly less than $2$ doubled units.
  \item \emph{(Fixed finite price schedules.)} For every $R < 3$ and every fixed finite list of per-value price functions $p_1, \dots, p_r$ with $p_k(u) \ge u$, there exists an LP-feasible instance at threshold $3 - 5t \ge R$ (gap $1$) admitting a legal history on which a primary configuration's local receipt is strictly less than $2$ doubled units.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:nogo} explains precisely why elevating prices or boosting larger-bundle capacities/rates cannot break $3$ within an arbitrary-legal-history local-receipt framework: any strict sub-$3$ proof must either constrain move selection by a global criterion, use global (non-local) terminal credit, or depart from $\eta$-based reduction altogether.

Next, motivated by whether the terminal packing theorem itself admits a $4/3$ boost, we establish two exact partial boost theorems under \emph{capped} capacities together with sharp counterexamples demonstrating that both hypotheses (the unit cap and the absence of zero-weight pairs) are strictly necessary. For $1 \le \lambda \le 4/3$, define the \emph{capped boosted capacities}
\begin{equation}\label{eq:capped-cap}
  c_i^{(\lambda)} := \begin{cases}
    \min(1, \lambda u_i) & \text{if } i \text{ lies in a present larger vertex of } G,\\
    1 & \text{otherwise.}
  \end{cases}
\end{equation}

\begin{theorem}[Partial Capped-$4/3$ Boosts and Necessary Hypotheses]\label{thm:boosts}
Let $G$ be any finite subfamily of labelled minimal thin bundles with any subset of different-label intersection edges, and let $1 \le \lambda \le 4/3$.
\begin{enumerate}
  \item \emph{(No triangles.)} Every feasible packing at capped boosted capacities $c_i^{(\lambda)}$ with $A = 0$ satisfies $P + Z \le 2\eta(G)$.
  \item \emph{(No larger weights.)} Every feasible packing at capped boosted capacities $c_i^{(\lambda)}$ with $Z = 0$ satisfies $P + 2A \le 2\eta(G)$.
  \item \emph{(Necessity of the unit cap.)} Omitting the cap at $1$ in~\eqref{eq:capped-cap} invalidates both~(1) and~(2): there is a $5$-vertex graph with $\eta(G) = 1$ and $A = Z = 0$ admitting a feasible packing at uncapped capacities $\frac{4}{3} u_i$ with $P = 11/5 > 2\eta(G)$.
  \item \emph{(Zero-weight-pair obstruction to rate scaling.)} Scaling larger-bundle objective weights to $(4/3)Z \le 2\eta(G)$ at original capacities $c_i$ holds when $G$ contains \emph{no pair vertices}, but fails on general subfamilies even when $P = A = 0$: there is a $9$-vertex graph with one zero-weight pair and eight triples satisfying $\eta(G) = 1$, $P = A = 0$, $Z = 14/9$, and $\frac{4}{3} Z = 56/27 > 2\eta(G)$.
\end{enumerate}
\end{theorem}

Finally, we isolate exact regimes where the integrality gap drops strictly below $3$ (reaching the sharp lower bound $2$ in two natural cases) and prove that a tempting greedy priority rule fails arbitrarily close to $3$.

\begin{theorem}[Special Exact Regimes and Greedy Priority Failure]\label{thm:regimes}
For finite restricted max-min fair allocation instances with nonnegative item values:
\begin{enumerate}
  \item \emph{(No fat items.)} If no item has scaled value $\ge 1$ at target $1$ (equivalently, $\max_i a_i < T^*/2$), then $T^* \le 2\,\OPT$.
  \item \emph{(All thin items at least $1/2$.)} With arbitrary fat items, if every thin item has scaled value $\ge 1/2$ at target $1$, then $T^* \le 2\,\OPT$.
  \item \emph{(Single thin size range.)} With arbitrary fat items, fix an integer $k \ge 3$ and suppose every thin item has scaled value in $[1/k, 1/(k-1))$. Then
  \[
    T^* \le \Bigl(3 - \frac{1}{k-1}\Bigr)\OPT,
  \]
  and in particular $T^* \le \frac{5}{2}\,\OPT$ when all thin values lie in $[1/3, 1/2)$.
  \item \emph{(Failure of irrevocable big-pair priority.)} For every $R \in (2, 3)$, there is a $4$-player instance with $T^* = \OPT = R$ in which every maximum-cardinality assignment of players to disjoint pairs of big items (under cutoff $1/2$ or $2/3$) leaves one player with zero remaining desired items.
\end{enumerate}
\end{theorem}

\subsection{Relation to prior work}\label{sec:prior}

Starting from Bansal and Sviridenko's $O(\log\log|\cP|/\log\log\log|\cP|)$ bound~\cite{BansalSviridenko2006}, Feige~\cite{Feige2008} obtained the first constant bound via the Lov\'{a}sz Local Lemma (made constructive by Haeupler, Saha, and Srinivasan~\cite{HaeuplerSahaSrinivasan2011}). Asadpour, Feige, and Saberi~\cite{AsadpourFeigeSaberi2012} achieved gap $4$ using Haxell's hypergraph matching theorem~\cite{Haxell1995}; Pol\'{a}\v{c}ek and Svensson~\cite{PolacekSvensson2015} gave a quasi-polynomial $(4+\varepsilon)$-approximation, and subsequent combinatorial refinements~\cite{AnnamalaiKalaitzisSvensson2017,ChengMao2018ICALP,DaviesRothvossZhang2020,ChengMao2019} achieved polynomial-time $(4+\varepsilon)$-approximation and existential gap bounds of $3.833$~\cite{JansenRohwedder2020,ChengMao2018arXiv} and $3.808$~\cite{ChengMao2019}.

Haxell and Szab\'{o}~\cite{HaxellSzabo2025} introduced the topological independence-complex framework using Aharoni--Haxell~\cite{AharoniHaxell2000} and Meshulam's deletion-or-explosion theorem~\cite{Meshulam2003} to obtain $3.534$. Boehmer and Huang~\cite{BoehmerHuang2026} simplified this to two snapshots and reached $3.4$ via the spectral homology bound of Aharoni, Berger, and Meshulam~\cite{AharoniBergerMeshulam2005}. Correia~\cite{Correia2026gap} lowered the gap to $13/4 = 3.25$ (with a Lean~4 formalization and a Farkas certificate showing $13/4$ is optimal in that six-row template; see also~\cite{Correia2026qptas} for a quasi-polynomial $(19/5+\varepsilon)$-approximation).

In our earlier preprint~\cite{Qian2026gap3124}, we introduced dynamic item capacities across pairs, larger bundles, and labelled triangles, proving a terminal packing theorem at rate $B = 6/13$ via ABM Gram weights and simultaneous bipartite tree assignment, and pairing it with multi-phase elevated pricing ($g$, $h$, a $7/8$-band discount, and a finite linear schedule) to reach $3.127436$ (v1--v2) and $3 + \frac{5\sqrt{205}-41}{246} < 3.124346$ (v3, Lean~4 verified). The present paper supersedes that entire machinery with a completely different, strictly stronger, and dramatically simpler proof: the new exact half-rate theorem ($B = 1/2$, Theorem~\ref{thm:half-rate}) eliminates the ABM spectral bound and bipartite tree assignment altogether via direct tight-row counting and three-triangle propagation, while the exact-value stop analysis (Section~\ref{sec:local}) eliminates every elevated pricing phase and finite linear schedule, landing cleanly on the exact bound $3$. Table~\ref{tab:history} summarizes the progression; the best known lower bound on the configuration-LP integrality gap remains $2$~\cite{ChanTangWu2018}.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{Progression of upper bounds on the configuration-LP integrality gap for restricted max-min fair allocation (Santa Claus).}\label{tab:history}
\begin{tabular}{@{}lcl@{}}
\toprule
Reference & Gap bound & Method / status \\
\midrule
Bansal--Sviridenko~\cite{BansalSviridenko2006} & $O(\frac{\log\log|\cP|}{\log\log\log|\cP|})$ & Constructive (poly-time) \\
Feige~\cite{Feige2008}; Haeupler et al.~\cite{HaeuplerSahaSrinivasan2011} & $O(1)$ & Lov\'{a}sz Local Lemma (poly-time) \\
Asadpour--Feige--Saberi~\cite{AsadpourFeigeSaberi2012} & $4$ & Hypergraph matching (QPTAS~\cite{PolacekSvensson2015}) \\
Annamalai--Kalaitzis--Svensson~\cite{AnnamalaiKalaitzisSvensson2017} & $12.33$ & Constructive (poly-time) \\
Cheng--Mao~\cite{ChengMao2018ICALP}; Davies et al.~\cite{DaviesRothvossZhang2020} & $6$ & Constructive (poly-time) \\
Cheng--Mao~\cite{ChengMao2019} & $4$ & Constructive (poly-time) \\
Correia~\cite{Correia2026qptas} & $19/5 = 3.8$ & Constructive (quasi-poly-time) \\
Jansen--Rohwedder~\cite{JansenRohwedder2020}; Cheng--Mao~\cite{ChengMao2018arXiv} & $3.833$ & Augmenting trees (existential) \\
Cheng--Mao~\cite{ChengMao2019} & $3.808$ & Augmenting trees (existential) \\
Haxell--Szab\'{o}~\cite{HaxellSzabo2025} & $3.534$ & Topological ($\eta$, 4 snapshots) \\
Boehmer--Huang~\cite{BoehmerHuang2026} & $3.4$ & Early-stop $\eta$ + ABM (2 snapshots) \\
Correia~\cite{Correia2026gap} & $13/4 = 3.25$ & 3-phase + product lemma (Lean~4) \\
Qian~\cite{Qian2026gap3124} & $3.127436 \to 3.124346$ & Dynamic $6/13$ + multi-phase (Lean~4) \\
\textbf{This paper (Thm.~\ref{thm:gap3})} & $\mathbf{3}$ \textbf{(exact)} & \textbf{Half-rate $1/2$ + value phase (Lean~4)} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:model} sets up the model, proves all required properties of augmented simplicial chains and $\eta$ from first principles, and defines doubled-unit payments and packing columns. Section~\ref{sec:half-rate} proves Theorem~\ref{thm:half-rate}. Section~\ref{sec:local} proves the exact-value stop local packing bound and completes Theorem~\ref{thm:gap3}. Section~\ref{sec:sylvester} constructs and analyzes the Sylvester-limit separation family (Theorem~\ref{thm:sylvester}). Section~\ref{sec:nogo} proves the near-three local-receipt obstruction (Theorem~\ref{thm:nogo}). Section~\ref{sec:boosts} proves the two partial capped-$4/3$ boost theorems and the $5$-vertex and $9$-vertex counterexamples (Theorem~\ref{thm:boosts}). Section~\ref{sec:regimes} proves the special regimes and greedy priority counterexample (Theorem~\ref{thm:regimes}). Appendix~\ref{app:repro} documents the exact rational verifier, the Lean~4.36.0 formalization, and open problems.

\section{Model, augmented simplicial chains, and topological criterion}\label{sec:model}

\subsection{Normalization and labelled bundle graphs}

All sets are finite. Given an instance $(\cP, \cI, (a_i)_{i\in\cI}, (R_p)_{p\in\cP})$ and a feasible $\CLP$ threshold $T > 0$ at target ratio $R > 0$, rescale item values to $u_i := (R/T) a_i$, normalizing the integral target to $1$ and the $\CLP$ threshold to $R$. Discard items with $u_i = 0$ (which never belong to a minimal bundle of value $\ge 1$ and never aid feasibility). For each player $p \in \cP$ with total LP weight $s_p := \sum_{C \in \cC(R,p)} x_{p,C} \ge 1$, divide every $x_{p,C}$ by $s_p$ so that every player has total configuration weight equal to $1$, while every item load remains at most $1$. Write $u(S) := \sum_{i\in S} u_i$.

A \emph{bundle} for player $p$ is an inclusion-minimal subset $S \subseteq R_p$ with $u(S) \ge 1$; every proper subset of $S$ has value strictly below $1$. A \emph{vertex} is a labelled bundle $(p, S)$. In the full allocation graph $G$, two vertices $(p, S)$ and $(q, T)$ are adjacent precisely when $p \neq q$ and $S \cap T \neq \varnothing$ (equal item sets of different players remain distinct adjacent vertices). For any player subset $Q \subseteq \cP$, let $G[Q]$ be the subgraph induced by vertices with labels in $Q$.

An item $i$ is \emph{fat} if $u_i \ge 1$ and \emph{thin} if $0 < u_i < 1$. Because a fat item already reaches $1$ by itself, it never appears in a minimal bundle of size $\ge 2$. In $G[Q]$, each fat item $f$ desired by $m_f$ players of $Q$ forms an isolated clique of $m_f$ singleton vertices disjoint from all other components: $m_f = 0$ contributes an empty factor, $m_f = 1$ contributes an isolated vertex, and $m_f \ge 2$ contributes a clique of size at least $2$. Every other vertex consists solely of thin items, forming the thin subgraph $G_{\mathrm{thin}}[Q]$ (or simply $G_{\mathrm{thin}}$ when $Q$ is fixed). A thin vertex of size $2$ is a \emph{pair}, and a thin vertex of size at least $3$ is a \emph{larger vertex}.

\subsection{Augmented simplicial chains and homological connectivity}\label{sec:chains}

Let $H$ be a finite simple graph and $I(H)$ its independence complex (all independent subsets of $V(H)$, including $\varnothing$). For each integer $j \ge 0$, let $\widetilde{C}_{j-1}(I(H))$ be the real vector space spanned by oriented independent $j$-subsets of $V(H)$, modulo alternating permutations of vertex order, with $\widetilde{C}_{-1}(I(H)) = \RR\cdot\varnothing$. Define the boundary operator $\partial_j : \widetilde{C}_{j-1}(I(H)) \to \widetilde{C}_{j-2}(I(H))$ linearly by $\partial_0(\varnothing) = 0$ and
\[
  \partial_j(v_0, \dots, v_{j-1}) := \sum_{r=0}^{j-1} (-1)^r (v_0, \dots, \widehat{v_r}, \dots, v_{j-1}) \qquad (j \ge 1).
\]
Double deletions cancel in opposite pairs, so $\partial_{j-1} \circ \partial_j = 0$ and $\im \partial_{j+1} \subseteq \ker \partial_j$. Define
\[
  \eta(H) := \min\bigl\{ j \ge 0 : \ker \partial_j \neq \im \partial_{j+1} \bigr\} \in \ZZ_{\ge 0} \cup \{\infty\},
\]
with $\min \varnothing := \infty$. Note that we index by \emph{face size} $j$ (so size $j$ corresponds to reduced homology degree $j-1$: $\widetilde{H}_{j-1}(I(H);\RR) = \ker \partial_j / \im \partial_{j+1}$). Because $\partial_j$ has integer entries, its rank over $\RR$ equals its rank over $\QQ$ by the minor criterion; thus all exact rational computations in Appendix~\ref{app:repro} compute the exact same parameter $\eta(H)$.

For any vertex $v \in V(H)$ and independent chain $x$ supported on faces avoiding $N[v] := \{v\} \cup N_H(v)$, write $v \ast x$ for the chain obtained by prefixing $v$ to each face of $x$. By definition of $\partial$,
\begin{equation}\label{eq:prefix}
  \partial(v \ast x) = x - v \ast \partial x,
\end{equation}
and similarly, for two nonadjacent vertices $u, v$ and a chain $b$ supported on faces avoiding $N[u] \cup N[v]$,
\begin{equation}\label{eq:double-prefix}
  \partial(uv \ast b) = v \ast b - u \ast b + uv \ast \partial b.
\end{equation}

We collect the complete toolkit of elementary facts about $\eta$ with self-contained proofs.

\begin{proposition}[Elementary properties of $\eta$]\label{prop:eta-props}
Let $H$, $H_1$, $H_2$ be finite graphs.
\begin{enumerate}
  \item \emph{(Empty graph, cones, and $\eta = 1$.)} $\eta(\varnothing) = 0$. If $H$ contains an isolated vertex, then $\eta(H) = \infty$. If $V(H) \neq \varnothing$, then $\eta(H) \ge 1$, with $\eta(H) = 1$ if and only if the complement graph $\overline{H}$ (the $1$-skeleton of $I(H)$) is disconnected. In particular, every clique $K_m$ ($m \ge 2$) and every complete bipartite graph $K_{a,b}$ ($a, b \ge 1$) has $\eta = 1$, and deleting any edge of $K_{a,b}$ connects the two sides in $\overline{H}$ and raises $\eta$ to at least $2$.
  \item \emph{(Disjoint union.)} $\eta(H_1 \sqcup H_2) = \eta(H_1) + \eta(H_2)$ (with $\infty + k = \infty$).
  \item \emph{(Vertex inequality and equality criterion.)} For every $v \in V(H)$,
  \begin{equation}\label{eq:vertex-move}
    \eta(H) \ge \min\bigl\{\eta(H - v),\; 1 + \eta(H - N[v])\bigr\}.
  \end{equation}
  Moreover, if $\eta(H - N[v]) = k < \infty$ and $\eta(H - v) \ge k + 2$, then $\eta(H) = k + 1$.
  \item \emph{(Edge deletion-or-explosion dichotomy~\cite{Meshulam2003}.)} If $\eta(H) < \infty$ and $e = uv \in E(H)$, then either $\eta(H - e) \le \eta(H)$ (\emph{legal deletion}) or $\eta(H - (N[u] \cup N[v])) \le \eta(H) - 1$ (\emph{legal explosion}).
  \item \emph{(Independent transversal criterion~\cite{AharoniHaxell2000}.)} If $G$ is a $|\cP|$-partite graph on player labels $\cP$ such that $\eta(G[Q]) \ge |Q|$ for every $Q \subseteq \cP$, then $G$ admits an independent transversal (an independent set containing one vertex per label in $\cP$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $H = \varnothing$, $\widetilde{C}_{-1} = \RR\cdot\varnothing$ and $\widetilde{C}_0 = 0$, so $\eta(\varnothing) = 0$. If $v \in V(H)$ is isolated, define $h : \widetilde{C}_{j-1} \to \widetilde{C}_j$ by $h(\sigma) = v \ast \sigma$ if $v \notin \sigma$ and $h(\sigma) = 0$ if $v \in \sigma$; by~\eqref{eq:prefix}, $\partial h + h\partial = I$ in all degrees (including $\varnothing$), so $\widetilde{C}_*(I(H))$ is acyclic and $\eta(H) = \infty$. When $V(H) \neq \varnothing$, $\partial_1(v) = \varnothing$ makes $\partial_1$ surjective onto $\widetilde{C}_{-1}$, so $\eta(H) \ge 1$. At size $1$, $\ker \partial_1$ consists of vectors in $\RR^{V(H)}$ whose coordinates sum to $0$, while $\im \partial_2$ is spanned by $w - v$ over edges $vw$ of $\overline{H}$, i.e., precisely the vectors summing to $0$ on each connected component of $\overline{H}$. Thus $\ker \partial_1 \neq \im \partial_2$ iff $\overline{H}$ has at least two components.

(2) Order $V(H_1)$ before $V(H_2)$. Every independent face of $H_1 \sqcup H_2$ decomposes uniquely as $\sigma_1 \sqcup \sigma_2$, identifying $\widetilde{C}_*(I(H_1 \sqcup H_2))$ with the size-graded tensor product $\widetilde{C}_*(I(H_1)) \otimes \widetilde{C}_*(I(H_2))$ with boundary $\partial(x \otimes y) = (\partial x) \otimes y + (-1)^{|x|} x \otimes (\partial y)$. Over $\RR$, in each size $j$ split $\ker \partial_j = \im \partial_{j+1} \oplus \mathcal{H}_j$, and choose a subspace $\mathcal{L}_j$ complementing $\ker \partial_j$ so that $\partial_j : \mathcal{L}_j \xrightarrow{\sim} \im \partial_j$. This decomposes each chain complex into a direct sum of zero-differential one-dimensional complexes $\mathcal{H}_j$ and two-term identity complexes $\mathcal{L}_j \xrightarrow{\sim} \im \partial_j$. Any tensor product containing a two-term identity factor is contractible by lifting in that factor with the tensor sign $(-1)^{\text{preceding sizes}}$. Hence $\widetilde{H}_{k-1}(I(H_1 \sqcup H_2);\RR) \cong \bigoplus_{i+j=k} \widetilde{H}_{i-1}(I(H_1);\RR) \otimes \widetilde{H}_{j-1}(I(H_2);\RR)$, so the smallest nonzero size adds.

(3) Let $j := \eta(H)$. If $j = \infty$ there is nothing to prove; otherwise take a nonbounding cycle $z$ of size $j$ in $I(H)$, and decompose $z = a + v \ast b$ where $a$ avoids $v$ and $b$ is a chain of size $j - 1$ in $I(H - N[v])$. Then $0 = \partial z = (\partial a + b) - v \ast \partial b$, so $\partial b = 0$ and $\partial a = -b$. If $b$ does not bound in $I(H - N[v])$, then $\eta(H - N[v]) \le j - 1$, giving $j \ge 1 + \eta(H - N[v])$. Otherwise $b = \partial c$ in $I(H - N[v])$; then $a + c = z + \partial(v \ast c)$ is a cycle of size $j$ in $I(H - v)$ that cannot bound in $I(H - v)$ (else $z$ would bound in $I(H)$), giving $\eta(H - v) \le j$. This proves~\eqref{eq:vertex-move}.

For the equality criterion, assume $\eta(H - N[v]) = k < \infty$ and $\eta(H - v) \ge k + 2$. By~\eqref{eq:vertex-move}, $\eta(H) \ge k + 1$. Take a nonbounding cycle $b$ of size $k$ in $I(H - N[v])$. Since $k < k + 2 \le \eta(H - v)$, $b$ is a boundary in $I(H - v)$: write $b = \partial a$ for some chain $a$ of size $k + 1$ in $I(H - v)$. By~\eqref{eq:prefix}, $z := v \ast b - a$ is a cycle of size $k + 1$ in $I(H)$. If $z = \partial(x + v \ast y)$ in $I(H)$ (with $x$ avoiding $v$ and $y$ in $I(H - N[v])$), comparing the $v$-prefixed terms via~\eqref{eq:prefix} gives $b = -\partial y$ in $I(H - N[v])$, contradiction. Thus $z$ does not bound in $I(H)$, proving $\eta(H) = k + 1$.

(4) Set $j := \eta(H) < \infty$ (note $j \ge 1$ since $E(H) \neq \varnothing$), and suppose $\eta(H - e) > j$. Take a nonbounding cycle $z$ of size $j$ in $I(H)$. Since $\eta(H - e) > j$, there is a filling $y \in \widetilde{C}_j(I(H - e))$ with $\partial y = z$. Split $y = y_{\mathrm{old}} + uv \ast b$, where $y_{\mathrm{old}}$ uses faces of $I(H)$ and $b$ has size $j - 1$ in $I(H - (N[u] \cup N[v]))$. By~\eqref{eq:double-prefix},
\[
  z = \partial y_{\mathrm{old}} + v \ast b - u \ast b + uv \ast \partial b.
\]
Since $z$ and $\partial y_{\mathrm{old}}$ contain no faces with $\{u, v\}$, we have $\partial b = 0$. If $b = \partial c$ in $I(H - (N[u] \cup N[v]))$, then $y - \partial(uv \ast c)$ has no faces containing $\{u, v\}$ and still has boundary $z$, contradicting that $z$ does not bound in $I(H)$. Hence $\eta(H - (N[u] \cup N[v])) \le j - 1$.

(5) Let $\Delta(\cP)$ be the full augmented simplex on $\cP$. We build a chain map $\phi : \widetilde{C}_*(\Delta(\cP)) \to \widetilde{C}_*(I(G))$ sending $\varnothing \mapsto \varnothing$ and carrying each nonempty face $Q \subseteq \cP$ into $\widetilde{C}_{|Q|-1}(I(G[Q]))$. By induction on $|Q| \ge 1$, $\phi(\partial Q)$ is a cycle of size $|Q| - 1$ in $I(G[Q])$; since $\eta(G[Q]) \ge |Q|$, choose any filling $\phi(Q) \in \widetilde{C}_{|Q|-1}(I(G[Q]))$ with $\partial\phi(Q) = \phi(\partial Q)$. Let $\pi : \widetilde{C}_*(I(G)) \to \widetilde{C}_*(\Delta(\cP))$ project each oriented face to the oriented face of its player labels, killing faces with repeated labels. Then $\pi$ is a chain map: if a face has a single repeated label in positions $r < s$, deleting position $r$ or $s$ yields the same oriented simplex up to reordering sign $(-1)^{s-r-1}$, while the deletion signs differ by $(-1)^{s-r}$, so they cancel; faces with more repetitions map to $0$ on both sides. By induction on $|Q|$, $\pi(\phi(Q)) = Q$: it holds for $\varnothing$, and for $|Q| \ge 1$, $\pi(\phi(Q))$ lies in the one-dimensional space $\RR \cdot Q$ with $\partial(\pi(\phi(Q))) = \pi(\phi(\partial Q)) = \partial Q \neq 0$. Thus $\pi(\phi(\cP)) = \cP \neq 0$, so $\phi(\cP)$ contains an independent face of size $|\cP|$ hitting every label once.
\end{proof}

Notice an immediate operational corollary of Proposition~\ref{prop:eta-props}(1) and~(4): legal moves preserve finiteness of $\eta$, so no legal deletion can ever isolate a vertex. Consequently, at any surviving vertex $v$ of a graph with finite $\eta$, repeatedly deleting legal incident edges must eventually reach an explodable incident edge; we call this \emph{forcing an explosion at $v$}.

\subsection{Doubled-unit payments, stops, and packing columns}\label{sec:payments}

Throughout Sections~\ref{sec:half-rate}--\ref{sec:boosts} we account in \emph{doubled units}, so each legal explosion has budget $2$. A \emph{batch} is a finite sequence of legal deletions and $q > 0$ legal explosions. A \emph{cover} of a batch is a set of items $U$ intersecting every vertex removed by its explosions (deletions remove no vertices). In a pricing phase with nonnegative item prices $p_i$, each distinct item newly added to the cumulative paid set is paid once at price $p_i$, while previously paid items may be reused for free. A batch is \emph{affordable} at prices $p_i$ if the price of its newly covered items is at most $2q$. A \emph{stop} at prices $p_i$ is a finite-$\eta$ graph admitting neither a legal deletion nor an affordable batch. Because every legal move strictly reduces $|V(H)| + |E(H)|$, any phase executing legal deletions and affordable batches terminates at a stop. Every original vertex avoiding the paid item set survives to the stop.

In any remaining thin graph $G$ with item capacities $c_i$, a \emph{packing} assigns nonnegative weights to three column types:
\begin{itemize}
  \item \emph{Pair columns}: weight $p_e \ge 0$ on a surviving pair vertex $e = \{i, j\}$, using load $p_e$ at $i$ and $j$, with doubled objective $1$ per unit;
  \item \emph{Triangle columns}: weight $t_T \ge 0$ on a triple $T = \{i, j, k\}$ for which all three pair vertices $\{i,j\}, \{i,k\}, \{j,k\}$ of a \emph{single} player label are present in $G$, using load $t_T$ at $i, j, k$, with doubled objective $2$ per unit;
  \item \emph{Larger columns}: weight $z_v \ge 0$ on a surviving larger vertex $v$ ($|v| \ge 3$), using load $z_v$ at every $i \in v$, with doubled objective $1$ per unit.
\end{itemize}
Feasibility requires that the total weight of all columns containing item $i$ is at most $c_i$ for every $i$. Writing $P := \sum_e p_e$, $A := \sum_T t_T$, and $Z := \sum_v z_v$, the standard doubled objective is $P + 2A + Z$. Given a configuration $C$ of player $p$ with paid subset $D$ and unpaid remainder $S := C \setminus D$, a \emph{local receipt} for $C$ sums the prices actually paid on $D$ plus the maximum doubled packing objective achievable by player $p$ alone on the surviving bundles inside $S$ under the stop capacities of $G_*$ (before multiplying by the LP weight $x_{p,C}$).

\section{The exact half-rate packing theorem}\label{sec:half-rate}

In this section we prove Theorem~\ref{thm:half-rate}. Let $G$ be any finite graph whose vertices form an arbitrary subfamily of labelled minimal thin bundles, with any subset of the different-label intersection edges. Recall that an item $i$ is \emph{nonunit} in $G$ if it belongs to at least one larger vertex ($|v| \ge 3$) of $G$, with dynamic capacity $c_i := u_i < 1$, and \emph{unit} otherwise, with capacity $c_i := 1$. Write $c(U) := \sum_{i\in U} c_i$. For any larger vertex $v$ of size $m := |v| \ge 3$, every proper subset $v - i$ has $c(v - i) = u(v - i) < 1$; summing over all $m$ choices of $i \in v$ yields
\begin{equation}\label{eq:larger-cap}
  c(v) < \frac{m}{m-1} \le \frac{3}{2}.
\end{equation}
For any pair vertex $e$, every proper subset is a singleton of capacity $\le 1$, so $c(e) \le 2$. Thus every vertex $v$ satisfies $c(v) \le 2$, and every proper subset of any vertex has capacity at most $1$ (strictly below $1$ for larger vertices).

\subsection{Minimal counterexample, batch loss, and local exclusions}\label{sec:hr-setup}

Assume for contradiction that Theorem~\ref{thm:half-rate} fails. Because the class of allowed graphs is closed under edge deletion, vertex deletion, and closed-neighborhood removal, pick a counterexample $G$ minimizing first $|V(G)|$ and then $|E(G)|$. Then $V(G) \neq \varnothing$, $0 < \eta(G) < \infty$, and $E(G) \neq \varnothing$ (no isolated vertex). Since edge deletion preserves all packing columns and capacities, minimality implies that no edge deletion is legal; by Proposition~\ref{prop:eta-props}(4), \emph{every edge of $G$ is explodable}.

The feasible packing polytope is nonempty ($0$ is feasible), closed, and bounded (each column weight is bounded by an incident capacity), so it attains a maximum objective strictly exceeding $2\eta(G)$. Maximizing coordinates successively on the optimal face selects an \emph{extreme} optimal packing $(p_e, t_T, z_v)$. Its positive columns are linearly independent on the tight item rows: otherwise a nontrivial linear dependence among positive columns on tight rows would yield small opposite feasible perturbations (respecting positivity and the finitely many slack rows), whose average is optimal, contradicting extremality. In particular, positive columns have distinct item supports.

\begin{lemma}[Batch loss bound and full vertex support]\label{lem:batch-loss}
In the minimal counterexample $G$ with extreme optimal packing $(p_e, t_T, z_v)$:
\begin{enumerate}
  \item For any legal batch with $q > 0$ explosions and item cover $U$ hitting all removed vertices, removing those vertices leaves a feasible packing on the surviving graph whose loss in $P + 2A + Z$ is at most
  \begin{equation}\label{eq:batch-loss}
    L(U) := c(U) - \sum_{e \subseteq U} p_e - \sum_{T \subseteq U} t_T - \sum_v (|v \cap U| - 1)_+ z_v,
  \end{equation}
  where $x_+ := \max(0, x)$ and all capacities and weights are evaluated in $G$. In particular, $L(U) > 2q$ for every legal batch (\emph{no paying batch exists}).
  \item Every vertex of $G$ participates in at least one positive column (each larger vertex has $z_v > 0$; each pair vertex has $p_e > 0$ or belongs to a positive triangle).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Keep every column whose support is disjoint from $U$ (its defining vertices survive). For each triangle $T$ hit in exactly one item by $U$, convert its weight $t_T$ into pair weight on the opposite pair $T \setminus U$ of the same label, which avoids $U$ and therefore survives (adding to any existing or converted weight on that pair). Drop all other hit columns. No item load increases, and removing vertices can only turn nonunit items into unit items, weakly increasing capacities. Thus the converted packing is feasible on the reduced graph.

Measure objective loss against the total load consumed inside $U$. A pair $e$ hit $r \in \{0,1,2\}$ times loses $0, 1, 1$ per unit while contributing $r$ to item loads in $U$, saving $1$ when $r = 2$. A larger vertex $v$ hit $r$ times loses $0$ if $r = 0$ and $1$ if $r \ge 1$, saving $(r-1)_+$. A triangle $T$ hit $r \in \{0,1,2,3\}$ times loses $0, 1, 2, 2$ per unit (saving $1$ at $r = 1$ via conversion to a pair of objective $1$, and saving $1$ at $r = 3$ against its three item loads). Summing item loads over $i \in U$ and upper-bounding each by $c_i$ yields~\eqref{eq:batch-loss}. Since $\eta$ drops by at least $q$, minimality of $G$ implies that the surviving graph has objective at most $2(\eta(G) - q)$, forcing $L(U) > 2q$.

(2) Suppose vertex $v$ participates in no positive column. By~\eqref{eq:vertex-move}, either $\eta(G - v) \le \eta(G)$ or $\eta(G - N[v]) \le \eta(G) - 1$. In the first case the entire packing survives intact in $G - v$; in the second case covering $N[v]$ with the item set $v$ loses at most $c(v) \le 2$ by the conversion of~(1). Both contradict minimality of $G$.
\end{proof}

We call a legal batch with $L(U) \le 2q$ a \emph{paying batch}. Note that any single explosion of edge $uv$ can be covered by $u \cup v$, and forcing an explosion at a surviving vertex $v$ adds at most $c(v \setminus U_{\mathrm{prev}}) + 1$ to the cover capacity (since the neighbor's items outside $v$ form a proper subset of that neighbor, of capacity at most $1$).

\begin{lemma}[Basic exclusions]\label{lem:basic-excl}
In the minimal counterexample $G$:
\begin{enumerate}
  \item Every two adjacent vertices share exactly one item.
  \item Every vertex has an incident edge through each of its items.
  \item For every triangle $T = \{i, a, b\}$ (with all three pairs of one label present in $G$), every neighbor of the pair $ia$ through item $i$ misses both $a$ and $b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If adjacent vertices $u, v$ shared two distinct items $x, y$, then $u \cup v = (u - x) \cup (v - y)$ would be covered by two proper subsets of total capacity at most $1 + 1 = 2$, so exploding $uv$ pays immediately.

(2) If no neighbor of $v$ used $x \in v$, explode any incident edge $vw$ (through some $y \in v \cap w$); then $(v - x) \cup (w - y)$ covers $N[v] \cup N[w]$ at capacity at most $1 + 1 = 2$, paying immediately.

(3) Let $w$ be a neighbor of $ia$ through $i$. By~(1), $a \notin w$. Suppose $b \in w$. Since $i, b \in w$ and $ib$ already reaches value $1$, minimality forces $w = ib$ (with a different label from the triangle). Explode the edge $(ia, w)$: the union $\{i, a, b\}$ has capacity at most $3$. The triangle's own copy of $ib$ has the same label as $ia$ (so it is nonadjacent to $ia$) and shares two items with $w$ (so by~(1) it cannot be adjacent to $w$); hence it survives with both items already covered. Forcing an explosion at this surviving $ib$ adds at most $1$ to the cover (the new neighbor's private proper subset), giving a $2$-step batch of total capacity at most $4$, a paying batch.
\end{proof}

Observe that properties~(1) and~(3) are hereditary under taking subgraphs, so they persist throughout any multi-step batch.

\subsection{Spoke direction and two columns through one item}\label{sec:spokes}

At any surviving pair vertex $ij$ (of any label), we can \emph{direct a step through $j$} as follows: exhaust legal deletions of edges incident to $ij$ through $j$ until either an incident edge through $j$ becomes explodable (a \emph{success}, whose neighbor $w$ meets $ij$ at $j$ and misses $i$ by Lemma~\ref{lem:basic-excl}(1)), or no edges through $j$ remain incident to $ij$. In the latter case, force an explosion at $ij$ through its remaining incident edges (all of which pass through $i$); we call this an \emph{omission}, and its neighbor $w$ alone covers all vertices removed at this step (since $w$ contains $i$ and hits every remaining neighbor of $ij$), adding at most $c(w \setminus U_{\mathrm{prev}}) \le 2$---and at most $1$ if $i$ is already paid.

\begin{lemma}[Independent spokes]\label{lem:indep-spokes}
Suppose $\{i j_1, \dots, i j_r\}$ is a collection of mutually nonadjacent pair vertices through a common item $i$, with distinct outer items $j_1, \dots, j_r$. Directing sequentially through each still-uncovered outer item $j_m$ either terminates early with a paying prefix of cost $\le 2q$, or completes in $q \le r$ steps covering $\{i, j_1, \dots, j_r\}$ at total capacity at most $c_i + 2q$. Moreover, if $c_i = 1$ and a specified outer item $h \in \{j_1, \dots, j_r\}$ is processed first, the completed cover has capacity at most $c_h + 2q$.
\end{lemma}

\begin{proof}
Process $j_1, \dots, j_r$ in order (putting $h$ first when specified), skipping any $j_m$ already covered by an earlier neighbor. Before $j_m$ is covered, its pair $i j_m$ still survives: earlier successes used neighbors missing $i$ and missing $j_m$ (else $j_m$ would already be covered), and all pairs in the collection are mutually nonadjacent. If an omission occurs at step $q$, its neighbor contains $i$, so the union of the $q$ chosen neighbors alone covers every removed vertex in all $q$ steps (each earlier explosion at $i j_\ell$ had its neighbor through $j_\ell$ covered by itself, and its neighbors through $i$ covered by $i$ in the omission neighbor), at total capacity at most $2q$---a paying batch. If no omission occurs, $q$ successes cover all removed vertices using $\{i\}$ plus the $q$ neighbors (each neighbor has capacity at most $2$, giving total capacity at most $c_i + 2q$). When $c_i = 1$ and $h$ is processed first, the first neighbor contains $h$ and has capacity at most $c_h + 1$, so $\{i\}$ plus the $q$ neighbors costs at most $1 + (c_h + 1) + 2(q - 1) = c_h + 2q$.
\end{proof}

\begin{lemma}[Single and double column bounds]\label{lem:two-cols}
Let $i$ be any item in $G$.
\begin{enumerate}
  \item Every single positive pair or triangle column through $i$ has weight strictly less than $c_i$.
  \item Any two distinct positive pair or triangle columns through $i$ with weights $s, t$ satisfy
  \begin{equation}\label{eq:two-cols}
    s + t < c_i,
  \end{equation}
  and if $c_i = 1$ and at least one of the two columns is a triangle containing an item $h \neq i$, then
  \begin{equation}\label{eq:two-cols-h}
    s + t < c_h.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Apply Lemma~\ref{lem:indep-spokes} to the single pair (one spoke) or the two nonadjacent pairs of the triangle through $i$ (two spokes of the same label). Completion covers the full support at capacity at most $c_i + 2q$, saving the column weight in~\eqref{eq:batch-loss}. Since no batch pays, the weight is $< c_i$.

(2) Consider all pair vertices through $i$ belonging to the two columns (one per pair column, two of the same label per triangle column). Note that if both columns share a spoke item, we pick one representative per distinct outer item if all pairs are mutually nonadjacent.

\emph{Case 1: No two chosen pairs through $i$ are adjacent.} Apply Lemma~\ref{lem:indep-spokes} (placing $h$ first when proving~\eqref{eq:two-cols-h}). Completion covers the entire supports of both columns at capacity at most $c_i + 2q$ (respectively $c_h + 2q$), saving $s + t$ in~\eqref{eq:batch-loss}, which forces $s + t < c_i$ (respectively $s + t < c_h$).

\emph{Case 2: Two pairs $ia, ib$ from the two columns are adjacent.} Then $a \neq b$ by Lemma~\ref{lem:basic-excl}(1). Explode the edge $(ia, ib)$ as step $1$, covering $\{i, a, b\}$ at capacity $c_i + c_a + c_b \le c_i + 2$. (When proving~\eqref{eq:two-cols-h} with $h \in \{a, b\}$, note $c_i + c_a + c_b \le c_h + 2$ immediately.) If the column containing $ia$ is a triangle $iax$, then $x \neq b$ by Lemma~\ref{lem:basic-excl}(3); its opposite pair $ax$ has the same label as $ia$ and is disjoint from $ib$, so $ax$ survives step $1$. Symmetrically, if the second column is a triangle $iby$, then $y \neq a$ and $by$ survives step $1$. (The missing items $x, y$ may coincide.)

If both columns are pairs, step $1$ already covers both supports and saves $s + t$, giving~\eqref{eq:two-cols}. Otherwise, direct each surviving opposite pair (at most two: $ax$ toward $x$, and $by$ toward $y$) through its still-uncovered missing item, processing $h$ first if $h \in \{x, y\}$ when proving~\eqref{eq:two-cols-h}. Each success adds at most $2$ to the cover capacity (and when $h$ is processed at step $2$, its neighbor contains $h$ and has capacity $\le c_h + 1$, replacing $2$ by $c_h + 1$ and lowering the running cap from $c_i + 2q = 1 + 2q$ to $c_h + 2q$). If an omission occurs at $ax$, its neighbor contains the already paid $a$ and therefore adds at most $1$ to the cover, making the prefix cost at most $3 + 2(q-2) + 1 = 2q$, a paying batch. Similarly, if $by$ disappears while $y$ is still uncovered during the step at $ax$, then $x \neq y$ and $ax$ was disjoint from $by$, so the neighbor of $ax$ must have contained the already paid $b$; that neighbor thus adds at most $1$, again giving a paying prefix of cost at most $2q$. If $x = y$, a single success covers both. Otherwise all remaining missing items are covered at total capacity at most $c_i + 2q$ (or $c_h + 2q$ when proving~\eqref{eq:two-cols-h}), saving $s + t$ in~\eqref{eq:batch-loss}. Nonpayment yields~\eqref{eq:two-cols} and~\eqref{eq:two-cols-h}.
\end{proof}

\subsection{Larger vertices, pair exclusion, and tight-row counting}\label{sec:larger-count}

For every larger vertex $v$ of size $m := |v| \ge 3$, define its residual margin
\[
  b_v := c(v) - 1 - (m - 1) z_v.
\]

\begin{lemma}[Larger vertices and pairs]\label{lem:larger-pairs}
In the minimal counterexample $G$:
\begin{enumerate}
  \item Every larger vertex $v$ of size $m \ge 3$ and every $i \in v$ satisfy
  \begin{equation}\label{eq:bv}
    0 < b_v < c_i - (m - 1)z_v, \qquad c(v) < 2 - c_i.
  \end{equation}
  \item No pair vertex (whether of positive or zero pair weight) has two nonunit endpoints.
  \item Every positive pair or triangle column of weight $t$ containing $i \in v$ satisfies
  \begin{equation}\label{eq:t-bv}
    t < b_v < 1 - c_i - (m - 1)z_v.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Forcing an explosion at $v$ covers $v$ and its neighbor's private proper subset at capacity at most $c(v) + 1$, saving $(m-1)z_v$ in~\eqref{eq:batch-loss}; nonpayment gives $2 < c(v) + 1 - (m-1)z_v = 2 + b_v$, hence $b_v > 0$. Since $c(v - i) < 1$, $b_v = c_i + c(v - i) - 1 - (m-1)z_v < c_i - (m-1)z_v$. For the last inequality, dropping each item $j \in v - i$ in turn gives $c(v - i) - c_j < 1 - c_i$; summing over the $m - 1$ choices of $j$ gives $(m - 2)c(v - i) < (m - 1)(1 - c_i)$, so
\[
  c(v - i) < \frac{m - 1}{m - 2}(1 - c_i) \le 2(1 - c_i),
\]
whence $c(v) = c_i + c(v - i) < 2 - c_i$.

(2) Let $ij$ be any pair vertex with $i \in v$ (a larger vertex). Since $u_i + u_j \ge 1$ and every proper subset of $v$ has value $< 1$, we have $j \notin v$. Test the following batch:
\begin{itemize}
  \item If $ij$ and $v$ are adjacent, explode them in one step, covering $v \cup \{j\}$ at capacity $c(v) + c_j$.
  \item If $ij$ and $v$ are nonadjacent, explode $ij$ through $j$ (exists by Lemma~\ref{lem:basic-excl}(2)) with neighbor $w$. By Lemma~\ref{lem:basic-excl}(1), $i \notin w$. If $w$ contained some $h \in v - i$, then $c_i + c_h < 1$ and $c(w \setminus \{h\}) \le 1$, so covering $w \cup \{i\}$ costs at most $c_i + c_h + 1 < 2$, paying in one step. Thus $w$ misses $v$, so $v$ survives. Force an explosion at $v$ as step $2$, counting $i$ once: total cover capacity is at most $c(v) + c_j + 2$ (using $c(w \setminus \{j\}) \le 1$ and the second neighbor's private proper subset $\le 1$).
\end{itemize}
In both cases, the net cover capacity minus $2q$ is at most $c(v) + c_j - 2$. If both $i$ and $j$ were nonunit, choose $i$ to be the endpoint of larger capacity ($c_j \le c_i$) and let $v$ be a larger vertex containing $i$; then by~\eqref{eq:bv}, $c(v) + c_j < (2 - c_i) + c_i = 2$, yielding a paying batch (with zero savings needed).

(3) For a positive pair $ij$ of weight $t$ with $i \in v$, $j$ is unit ($c_j = 1$) by~(2). The two tests in~(2) cover both $v$ and $ij$, saving $t + (m-1)z_v$, so nonpayment forces $c(v) + 1 - t - (m-1)z_v > 2$, i.e., $t < b_v$.

For a positive triangle $iab$ of weight $t$ with $i \in v$, items $a, b$ are unit by~(2) and outside $v$. If $v$ is adjacent to $ia$ (or $ib$), explode that edge: by Lemma~\ref{lem:basic-excl}(1), $v$ misses $b$ and $a$ does not belong to $v$, and $ab$ has the same label as $ia$ and avoids $v$, so $ab$ survives. Forcing at $ab$ gives a $2$-step cover of $v \cup \{a, b\}$ plus the second neighbor's private part at capacity at most $c(v) + 3$, saving $t + (m-1)z_v$, whence $c(v) + 3 - t - (m-1)z_v > 4$, i.e., $t < b_v$.

Otherwise $v$ is nonadjacent to both $ia$ and $ib$. Direct $ia$ through $a$ and then $ib$ through $b$ (Lemma~\ref{lem:indep-spokes}). Each success uses a neighbor missing $i$ and missing the opposite outer item (by Lemma~\ref{lem:basic-excl}(3)). An omission pays the prefix immediately. If either neighbor contained some $h \in v - i$, then replacing the cost of that neighbor plus $i$ by $c_i + c_h + 1 < 2$ makes the prefix (at step $1$ or $2$) cost strictly less than $2q$, paying immediately. Hence $v$ survives both steps, and forcing an explosion at $v$ as step $3$ gives total cover capacity at most $c(v) + 5$, saving $t + (m-1)z_v$; nonpayment yields $c(v) + 5 - t - (m-1)z_v > 6$, i.e., $t < b_v$. Finally, $b_v = c(v) - 1 - (m-1)z_v < 1 - c_i - (m-1)z_v$ by~\eqref{eq:bv}.
\end{proof}

We now complete the proof of Theorem~\ref{thm:half-rate} by counting tight rows against positive columns.

\begin{proof}[Proof of Theorem~\ref{thm:half-rate}]
Assign each positive column one unit of counting mass, split equally among the items in its support. The initial mass at item $i$ is
\[
  H_i := \frac{1}{2}\#\{\text{positive pairs } \ni i\}
       + \frac{1}{3}\#\{\text{positive triangles } \ni i\}
       + \sum_{\substack{v \ni i\\ |v| \ge 3}} \frac{1}{m_v},
\]
where all counts and sums range over positive columns only and $m_v := |v|$. By linear independence of positive columns on the tight item rows, the total mass $\sum_i H_i$ equals the number of positive columns and is therefore at most the number of tight item rows:
\begin{equation}\label{eq:rank-bound}
  \sum_{i} H_i \le \#\{\text{tight item rows}\}.
\end{equation}

Every tight unit row ($c_i = 1$) has no larger column and, by Lemma~\ref{lem:two-cols}, has at least three incident positive pair/triangle columns, so $H_i \ge 1$.

Now consider any tight nonunit row $i$ with capacity $a := c_i < 1$, and let $k$ be the number of positive pairs and triangles incident to $i$. By Lemma~\ref{lem:batch-loss}(2), at least one positive larger column contains $i$, so $\sum_{v \ni i} 1/m_v > 0$. If $k \ge 3$, then already $H_i \ge 3 \cdot \frac{1}{3} + \sum_{v\ni i} 1/m_v > 1$. We treat $k = 0, 1, 2$ in turn.

\emph{Case $k = 0$.} Suppose $H_i = \sum_{v \ni i} 1/m_v \le 1$. Since $\sum_{v \ni i} z_v = a > 0$, some larger vertex $v \ni i$ of size $m := m_v \ge 3$ satisfies $z_v \ge a / m$. Set $b := b_v$; by~\eqref{eq:bv}, $0 < b < a - (m-1)z_v \le a/m$. Explode $v$ through an item other than $i$ (Lemma~\ref{lem:basic-excl}(2)) with neighbor $u$ and cover union $U$. Since $u$ meets $v$ at a single item other than $i$, we have $i \notin u$. Net of $v$'s own saving $(m-1)z_v$, the loss bound~\eqref{eq:batch-loss} is at most $2 + b - \sum_{w \neq v, |w\cap U|\ge 2} (|w \cap U| - 1)z_w$, so nonpayment gives
\[
  \sum_{\substack{w \ni i,\, w \neq v\\ |w \cap U| \ge 2}} z_w < b.
\]
Next, consider any $w \ni i$ ($w \neq v$) with $|w \cap U| = 1$ (so $w \cap U = \{i\}$, whence $w$ is disjoint from $u$).
\begin{itemize}
  \item If $w$ is adjacent to $v$, exploding the edge $vw$ from the start has cover capacity $c(v) + c(w) - a$ and saves $(m-1)z_v + (m_w-1)z_w$, giving net loss bound $2 + b + b_w - a > 2$.
  \item If $w$ is nonadjacent to $v$, then $w$ survives the chosen explosion of $v$. Forcing an explosion at $w$ as step $2$ adds at most $c(w) - a + 1$ before $w$'s own saving $(m_w-1)z_w$, giving two-step net loss bound $4 + b + b_w - a > 4$.
\end{itemize}
Both subcases force $b + b_w > a$, which combined with $b_w < a - (m_w-1)z_w$ (by~\eqref{eq:bv}) gives $(m_w-1)z_w < b$. Since $m_w \ge 3$ implies $\frac{1}{m_w-1} \le \frac{3}{2m_w}$, summing over all $w \ni i$ ($w \neq v$) yields
\[
  a - z_v < b + \frac{3b}{2}\sum_{\substack{w \ni i\\ w \neq v}} \frac{1}{m_w}
  \le b\Bigl(1 + \frac{3}{2}\Bigl(1 - \frac{1}{m}\Bigr)\Bigr)
  \le (m - 1)b,
\]
where the final inequality holds because $(m-1) - (1 + \frac{3}{2}(1 - \frac{1}{m})) = \frac{(m-3)(2m-1)}{2m} \ge 0$ for all $m \ge 3$. On the other hand, $(m-1)z_v < a - b$ and $a > mb$ give
\[
  a - z_v > a - \frac{a-b}{m-1} = \frac{(m-2)a + b}{m-1} > \frac{(m-2)mb + b}{m-1} = (m-1)b,
\]
a contradiction. Therefore $H_i > 1$ whenever $k = 0$.

\emph{Case $k = 1$.} Let $t$ be the weight of the unique pair or triangle through $i$. By~\eqref{eq:bv} and~\eqref{eq:t-bv}, every positive larger column $v \ni i$ satisfies $(m_v - 1)z_v < a - b_v < a - t$. Since $\sum_{v \ni i} z_v = a - t > 0$, dividing by $a - t$ yields $\sum_{v \ni i} \frac{1}{m_v - 1} > 1$. Because $\frac{1}{m_v} \ge \frac{2}{3(m_v - 1)}$ for all $m_v \ge 3$, we obtain $\sum_{v \ni i} \frac{1}{m_v} > 2/3$, and hence $H_i > \frac{1}{3} + \frac{2}{3} = 1$.

\emph{Case $k = 2$.} Suppose $H_i \le 1$. If both small columns were pairs then $H_i > 1$, so at least one is a triangle, and $\sum_{v \ni i} 1/m_v \le 1/3$. For any such triangle of weight $t$, let $w$ be the weight of the other small column through $i$. By~\eqref{eq:t-bv} applied to $w$, we have $1 - a - w > (m_v - 1)z_v > 0$ for every $v \ni i$, and hence
\[
  \sum_{v \ni i} z_v < (1 - a - w)\sum_{v \ni i} \frac{1}{m_v - 1}
  \le (1 - a - w)\cdot \frac{3}{2}\sum_{v \ni i} \frac{1}{m_v}
  \le \frac{1 - a - w}{2}.
\]
Consequently,
\[
  t = a - w - \sum_{v \ni i} z_v > a - w - \frac{1 - a - w}{2} = 2a - 1 + \frac{1 - a - w}{2} > 2a - 1.
\]
By Lemma~\ref{lem:larger-pairs}(2), the other two items of this triangle are unit items. Neither can be a tight unit row of degree $3$: otherwise the larger of its other two incident column weights would be at least $(1 - t)/2$, whose sum with $t$ would be at least $(1 + t)/2 > a = c_i$, contradicting~\eqref{eq:two-cols-h} with $h := i$.

Perform the following discharging step: for every tight nonunit row $i$ with $k = 2$ and $H_i \le 1$, transfer $1/12$ to $i$ from each of the two unit items of every positive triangle incident to $i$. Since each triangle contains at most one nonunit item (Lemma~\ref{lem:larger-pairs}(2)), every unit item donates at most $1/12$ per incident positive triangle. A slack unit item retains nonnegative mass (at least $1/3 - 1/12$ per triangle). A tight unit donor has degree $d \ge 4$ and therefore retains at least $d(1/3 - 1/12) \ge 1$. Meanwhile, each receiving nonunit row gains $2/12 = 1/6$ per incident triangle, bringing each small column's contribution to at least $1/2$, plus its positive larger share $\sum_{v\ni i} 1/m_v > 0$; thus every tight nonunit row finishes strictly above $1$.

\emph{Equality and three-triangle propagation.} By~\eqref{eq:rank-bound}, the sum of final masses cannot exceed the number of tight rows, forcing equality everywhere: there are no tight nonunit rows, no transfers, and zero mass on every slack row. In particular, no positive larger column exists, and by Lemma~\ref{lem:batch-loss}(2) there are no larger vertices in $G$ at all. Every active item is a tight unit item incident to exactly $3$ positive triangles and no positive pair (a pair would give $H_i > 1$). The vector assigning weight $1/3$ to every positive triangle solves the tight system, and linear independence forces uniqueness: every positive triangle has weight $t_T = 1/3$, and by Lemma~\ref{lem:batch-loss}(2) every vertex of $G$ is a pair belonging to at least one positive triangle.

Pick any edge of $G$; it joins $ia$ (in some positive triangle $iax$) and $ib$ (in some positive triangle $iby$), which are distinct positive triangles because the three pairs of a triangle share a label and are mutually nonadjacent. Explode $(ia, ib)$ as step $1$ (covering $\{i, a, b\}$ at cost $3$). As in Lemma~\ref{lem:two-cols}, both opposite pairs $ax$ and $by$ survive with $x \neq b$ and $y \neq a$. Direct $ax$ through $x$ as step $2$: an omission adds at most $1$ and pays immediately ($3 + 1 = 4$). Otherwise its neighbor is a pair $xe$ (since all vertices are pairs). If $e \in \{i, a, b\}$, step $2$ adds at most $1$ and pays immediately; thus $x$ and $e$ are fresh, and step $2$ costs at most $2$ (total cost $5$).

Because every vertex of $G$ belongs to a positive triangle, $xe$ belongs to a positive triangle $xed$. This is a \emph{third} positive triangle distinct from $iax$ and $iby$, since both $iax$ and $iby$ already had at least two items in $\{i, a, b\}$ before step $2$, whereas $x, e \notin \{i, a, b\}$. At this point $iax$ is completely covered. If $y$ is still uncovered, $by$ still survives (as in Lemma~\ref{lem:two-cols}); if $d$ is still uncovered, then $\{e, d\}$ is disjoint from $\{i, a, b, x\}$, so $ed$ avoided the step-$1$ union, is disjoint from $ax$, and shares the label of $xe$ (hence is nonadjacent to $xe$), meaning $ed$ survives as well.

We are left with at most two surviving opposite pairs ($by$ and $ed$) with distinct paid endpoints $b, e$ and (possibly equal) uncovered endpoints $y, d$. Direct each remaining pair through its uncovered endpoint just as in Lemma~\ref{lem:two-cols}: an omission or the disappearance of one pair while its endpoint remains uncovered adds at most $1$ on that step, making the prefix cost at most $2q$ (paying immediately). Otherwise every step after step $1$ adds at most $2$, completing all three triangles $iax, iby, xed$ in $q \in \{2, 3, 4\}$ steps at cover capacity at most $2q + 1$, while saving $3 \cdot \frac{1}{3} = 1$ in~\eqref{eq:batch-loss}. Thus $L(U) \le 2q$, a paying batch, completing the contradiction.

Finally, for sharpness of the pair coefficient, let $G$ be the six differently labelled pairs on four items of value $u > 2/3$. The independent $1$-skeleton consists of three disjoint edges (the three perfect matchings of $K_4$), so $\eta(G) = 1$. Deleting edges within the four pairs outside one matching preserves $\eta = 1$ and leaves a $K_{2,4}$ stop whose minimum cover needs three items (value $3u > 2$), while the two disjoint pairs of one matching pack $P = 2 = 2\eta(G)$.
\end{proof}

\section{Exact-value stop local packing and unconditional gap three}\label{sec:local}

We now apply Theorem~\ref{thm:half-rate} to prove Theorem~\ref{thm:gap3} using a single reduction phase at exact item values $p_i := u_i$. Fix a player subset $Q \subseteq \cP$ with $\eta(G[Q]) < \infty$, and run the exact-value phase on the thin graph $G_{\mathrm{thin}}[Q]$ until reaching a stop $G_*$. Note that we start from the \emph{full} labelled thin bundle graph $G_{\mathrm{thin}}[Q]$, so for any player $p \in Q$ and any subset $S$ of $p$'s unpaid desired thin items, \emph{every} minimal bundle inside $S$ survives in $G_*$ with label $p$. (This completeness property is essential: if a label omitted some minimal bundles inside $S$, as in the six-pair $K_4$ stop when one player retains only a single pair out of four items of value $9/10$, the local packing below would fail.)

At the stop $G_*$, there are no legal deletions and no affordable batches at prices $p_i = u_i$. Hence every edge of $G_*$ is explodable. Moreover, the single-intersection, neighbor-through-every-item, and no-two-nonunit-ends tests of Lemmas~\ref{lem:basic-excl}(1)--(2) and~\ref{lem:larger-pairs}(2) used \emph{zero} packing savings and only capacity upper bounds $c_i \ge u_i$ (with $c_i = u_i$ on nonunits); therefore all three hold unconditionally at the exact-value stop $G_*$:
\begin{enumerate}
  \item[(S1)] Every two adjacent vertices in $G_*$ share exactly one item, and every vertex has a neighbor through each of its items.
  \item[(S2)] Forcing an explosion at a surviving vertex $v$ costs at most $u(v \setminus U_{\mathrm{prev}}) + 1$; in particular, if an initial explosion at $v$ leaves a surviving vertex $w$ whose value outside the step-1 union is at most $2 - u(v)$, the resulting two-step batch costs at most $(u(v) + 1) + (2 - u(v) + 1) = 4$, contradicting the stop.
  \item[(S3)] No pair vertex in $G_*$ has two nonunit endpoints (where nonunit status is defined globally in $G_*$).
\end{enumerate}
(Recounting previously paid items can only inflate upper bounds, so all batch cost estimates above remain valid.)

\begin{proposition}[Exact-value stop local packing]\label{prop:local}
Let $G_*$ be a finite-$\eta$ stop reached by the exact-value phase ($p_i = u_i$) from $G_{\mathrm{thin}}[Q]$, with global dynamic capacities $c_i$ ($c_i = u_i$ if $i$ lies in a larger vertex of $G_*$, else $c_i = 1$). Let $S$ be any subset of unpaid desired thin items of a player $p \in Q$, and set $h := u(S) - 1$. Then player $p$ can pack on the surviving bundles inside $S$ (under the global capacities $c_i$) a standard doubled objective of at least
\begin{equation}\label{eq:local-bound}
  \min\bigl(2,\; \max(0, h)\bigr).
\end{equation}
\end{proposition}

We break the proof of Proposition~\ref{prop:local} into three short lemmas. In arithmetic expressions below, we write an item letter for its value $u_i$.

\begin{lemma}[Within-label separation]\label{lem:sep}
Inside $S$, either all minimal bundles are pairs, or all minimal bundles are larger vertices, or there are no bundles at all.
\end{lemma}

\begin{proof}
Suppose first that a pair $ab$ and a larger vertex $V$ inside $S$ intersect at $b$. Explode $ab$ through $a$ (by~(S1)) with neighbor $W$, which misses $b$. If $W$ contained some $j \in V - b$, then $b + j < 1$ and $u(W) < 1 + j$ (strict minimality of $W$ when dropping $j$), so covering $\{b\} \cup W$ costs $b + u(W) < b + 1 + j < 2$, contradicting the stop. Thus $W$ misses $V$, so $V$ survives (it shares label $p$ with $ab$). Forcing at $V$ gives a two-step cover of total value at most $(a + b + 1) + (u(V) - b + 1) = 2 + a + u(V)$; nonpayment forces $a + u(V) > 2$. For every $j \in V - b$, minimality of $V$ gives $u(V) < 1 + j$, hence $a + j > (2 - u(V)) + (u(V) - 1) = 1$, so $aj$ is a pair of label $p$ in $G_*$.

Now, starting afresh from $G_*$, explode $aj$ through $j$ with neighbor $W'$. By~(S1), $a \notin W'$, and strict minimality of $W'$ gives $u(W') < 1 + j$ (even if $W'$ is a pair summing to exactly $1$).
\begin{itemize}
  \item If $b \notin W'$, then $ab$ survives (same label as $aj$ and disjoint from $W'$). Forcing at $ab$ gives total two-step value strictly below $(a + 1 + j) + (b + 1) = 2 + a + b + j < 4$, since $a < 1$ and $b + j < 1$, a contradiction.
  \item If $b \in W'$, then $V$ cannot be adjacent to $W'$ because they share two items $b, j$ (by~(S1)), and $V$ has the same label as $aj$; hence $V$ survives. Forcing at $V$ counts $b$ and $j$ only once, giving total two-step value strictly below $(a + 1 + j) + (u(V) - b - j + 1) = 2 + a + u(V) - b < 4$ (since $a < 1$ and $u(V) - b < 1$), a contradiction.
\end{itemize}
Thus no pair and larger bundle inside $S$ can intersect.

Finally, suppose a pair $ab$ and a larger bundle $V$ inside $S$ are disjoint. Let $r \in V$ have minimum value in $V$, and without loss of generality $a \ge b$. If $a < r$, then any two items of $V$ have sum $> a + b \ge 1$, contradicting that $V$ is a larger minimal bundle. Thus $a \ge r$, so $(V - r) \cup \{a\}$ has value $\ge u(V) \ge 1$ and contains a minimal bundle $T$. Because $u(V - r) < 1$ and $a < 1$, $T$ must contain $a$ and at least one item of $V - r$. Whether $T$ is a pair (meeting $V$) or larger (meeting $ab$), it contradicts the intersecting exclusion just proved.
\end{proof}

\begin{lemma}[Only larger bundles]\label{lem:only-larger}
If every minimal bundle inside $S$ is larger, then player $p$ can pack at least $\min(2, \max(0, h))$ in $S$ (in fact at least $\max(0, h)$).
\end{lemma}

\begin{proof}
We proceed by induction on $|S|$. If $h \le 0$, the empty packing suffices. Assume $h > 0$. List the items of $S$ in nonincreasing order of value, and let $v$ be the shortest prefix with $u(v) \ge 1$. Then $v$ is a minimal bundle (dropping any item drops at least the last item) and hence $|v| \ge 3$. Let $r$ and $s$ be the last and next-to-last items of $v$, so $r \le s$, $r + s < 1$, and the surplus $\tau := u(v) - 1$ satisfies $0 \le \tau < r$.

We claim $h < s$. Suppose to the contrary that $h \ge s$. Then $u(S \setminus v) = h - \tau \ge s - \tau > 0$. Let $E \subseteq S \setminus v$ be an inclusion-minimal subset satisfying $u(E) \ge s - \tau$. Then $E$ is nonempty, and every item of $E$ has value at most $r$, so dropping any element of $E$ gives
\[
  s - \tau \le u(E) < s - \tau + r < 1 - \tau = 2 - u(v).
\]
Explode $v$ through $r$ with neighbor $W$ (by~(S1), $W$ meets $v$ only at $r$).
\begin{itemize}
  \item If $W \cap E = \varnothing$, then $u((v - r) \cup E) = 1 + \tau - r + u(E) \ge 1 + s - r \ge 1$, so $(v - r) \cup E$ contains a minimal bundle $T$ of label $p$. Since $T$ misses $r$ and avoids $W$, $T$ survives the explosion with private value outside $v$ at most $u(E) < 2 - u(v)$, contradicting~(S2).
  \item If $W \cap E \neq \varnothing$, consider $T := (v - s) \cup E$. Its value is $1 + \tau - s + u(E) \ge 1$ with surplus $\tau - s + u(E) < r$. Dropping any item of $E$ reduces the value below $1$ by minimality of $E$, and dropping any item of $v - s$ loses at least $r$, strictly exceeding the surplus. Thus $T$ is itself a minimal bundle of label $p$. Moreover, $T$ shares $r$ and at least one item of $E$ with $W$, so by~(S1) $T$ cannot be adjacent to $W$ and therefore survives, again with private value outside $v$ at most $u(E) < 2 - u(v)$, contradicting~(S2).
\end{itemize}
Hence $h < s$ (in particular $h < 1$). Now place weight $\min(h, r)$ on the larger vertex $v$ (whose items all have capacity $u_i \ge r$). If $h \le r$, we are done. If $h > r$, set $S' := S \setminus \{r\}$; its excess is $u(S') - 1 = h - r > 0$, all bundles in $S'$ are still larger, and by induction player $p$ can pack weight at least $h - r$ in $S'$ (scaling down any excess to equal $h - r$ exactly). Adding this packing to weight $r$ on $v$ achieves total weight $h$: item $r$ is absent from $S'$, every item $i \in v - r$ has load at most $r + (h - r) = h < s \le u_i = c_i$, and every item outside $v$ receives load only from $S'$, respecting $c_i$.
\end{proof}

\begin{lemma}[Only pairs]\label{lem:only-pairs}
If every minimal bundle inside $S$ is a pair, then player $p$ can pack at least $\min(2, \max(0, h))$ in $S$ under the global stop capacities $c_i$ of $G_*$.
\end{lemma}

\begin{proof}
If $h \le 0$, the empty packing suffices. Assume $h > 0$. Every pair-free subset of $S$ has value strictly below $1$ (otherwise it would contain a minimal bundle). Let $a \ge b$ be the two largest items in $S$; they form a pair $ab$ (else no pair exists in $S$ and $u(S) < 1$). Consider three cases.

\emph{Case 1: No triangle exists in $S$.} Every pair in $S$ must contain $a$ (any pair $xy$ avoiding $a$ would satisfy $a \ge x, y$, making $axy$ a triangle). Thus $S \setminus \{a\}$ is pair-free, so $u(S \setminus \{a\}) < 1$ and $h < a$. Let $N_a$ be the set of items in $S \setminus \{a\}$ pairing with $a$. Then $S \setminus N_a$ is also pair-free, so $u(S \setminus N_a) < 1$ and hence $u(N_a) > h$. Distribute total pair weight $h$ across the pairs $\{a, j\}$ ($j \in N_a$) with weight at most $u_j \le c_j$ on each; item $a$ has load $h < a \le c_a$, achieving objective $h$.

\emph{Case 2: $S$ contains a complete $4$-set $K$ (all six pairs reach $1$).} By~(S3), at most one item of $K$ is nonunit in $G_*$. The remaining three items are all unit and form a triangle of label $p$; placing weight $1$ on this triangle achieves objective $2 \ge \min(2, h)$.

\emph{Case 3: $S$ contains a triangle but no complete $4$-set.} Let $c$ be a third largest item of $S$; by ordering, $abc$ is a triangle.
\begin{itemize}
  \item \emph{Subcase 3a: Both $a$ and $b$ are unit in $G_*$.} Let $C \subseteq S \setminus \{a, b\}$ be the set of all items pairing with $b$; every $j \in C$ satisfies $a + j \ge b + j \ge 1$ and therefore forms a triangle $abj$. Moreover, $(S \setminus (C \cup \{a\}))$ is pair-free (since $b$ is its largest element and pairs with none of its other elements), so $u(S) - a - u(C) < 1$, i.e., $h < a + u(C) < 1 + u(C)$. Set $T := \min(1, u(C))$, distribute total triangle weight $T$ across $\{abj : j \in C\}$ with load at most $u_j \le c_j$ on each $j \in C$, and place pair weight $1 - T$ on $ab$. Items $a$ and $b$ each receive load $T + (1 - T) = 1 = c_a = c_b$, and the total doubled objective is $2T + (1 - T) = 1 + T = \min(2, 1 + u(C)) \ge \min(2, h)$.
  \item \emph{Subcase 3b: One of $a, b$ is nonunit in $G_*$.} By~(S3), \emph{exactly} one of $a, b$ is nonunit (write $r \in \{a, b\}$ for its value, so $r \ge b$) and $c$ is unit. We claim no fourth item $d \in S \setminus \{a, b, c\}$ pairs with $a$. Suppose $ad$ were a pair. Because $S$ has no complete $4$-set, $c + d < 1$. Explode $ac$ through $c$ with neighbor $W$ (by~(S1), $a \notin W$). Note that $d \notin W$: since $c + d < 1$, any minimal bundle containing $\{c, d\}$ would be a larger vertex in $G_*$, contradicting that $c$ is unit. Thus $ad$ survives (same label $p$ as $ac$, disjoint from $W$). Forcing at $ad$ gives a two-step cover of total value strictly below $(a + c + 1) + (d + 1) = 2 + a + c + d < 4$ (as $a < 1$ and $c + d < 1$), contradicting the stop.

  Hence $S \setminus \{b, c\}$ is pair-free, so $u(S \setminus \{b, c\}) < 1$ and $h < b + c$. Assign triangle $abc$ weight $r$ and assign the pair opposite the nonunit item (both of whose endpoints are unit) weight $1 - r$. The nonunit item has load $r = c_{\text{nonunit}}$, the two unit items of $abc$ each have load $r + (1 - r) = 1$, and the doubled objective is $2r + (1 - r) = 1 + r \ge b + c > h$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
If $S$ contains no minimal bundle, then $u(S) < 1$, so $h < 0$ and~\eqref{eq:local-bound} is $0$. Otherwise Lemmas~\ref{lem:sep}, \ref{lem:only-larger}, and~\ref{lem:only-pairs} cover all cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap3}]
If $T^* = 0$, the empty allocation gives $\OPT \ge 0 = T^*/3$. Now assume $T^* > 0$, set $R := 3$, and rescale item values by $3 / T^*$ so that $\CLP(3)$ is feasible with unit player sums and item loads $\le 1$ (Section~\ref{sec:model}). To obtain an integral allocation of scaled value $1$ (hence unscaled value $T^*/3$), it suffices by Proposition~\ref{prop:eta-props}(5) to show $\eta(G[Q]) \ge |Q|$ for every $Q \subseteq \cP$.

Fix $Q \subseteq \cP$. If $Q = \varnothing$, $\eta(\varnothing) = 0 = |Q|$; if $\eta(G[Q]) = \infty$, the bound is immediate. Assume $\eta(G[Q]) < \infty$. Let $F$ be the number of distinct fat items desired by at least one player in $Q$. Because $\eta(G[Q]) < \infty$, no fat item has a single desirer in $Q$, so each of the $F$ fat items forms an isolated clique of size $\ge 2$ contributing $1$ to $\eta(G[Q])$ by Proposition~\ref{prop:eta-props}(1)--(2). Thus
\[
  \eta(G[Q]) = F + \eta(G_{\mathrm{thin}}[Q]).
\]
In the normalized $\CLP(3)$ solution restricted to $Q$, every configuration containing one or more fat items consumes at least its own weight in the aggregate fat-item load, which is at most $F$. Therefore the total LP weight $M$ of all-thin configurations of players in $Q$ satisfies $M \ge |Q| - F$.

Run the exact-value reduction phase ($p_i = u_i$) on $G_{\mathrm{thin}}[Q]$ to a stop $G_*$, performing $q \ge 0$ legal explosions. Then $\eta(G_{\mathrm{thin}}[Q]) \ge q + \eta(G_*)$. Let $D$ be the cumulative paid item set. For every all-thin configuration $C$ of player $p \in Q$, write $d_C := u(C \cap D)$ for its paid value and $S_C := C \setminus D$ for its unpaid remainder. Since $d_C + u(S_C) = u(C) \ge 3$, we have $u(S_C) - 1 \ge 2 - d_C$, and hence Proposition~\ref{prop:local} supplies a local packing for $(p, C)$ on $S_C$ of doubled objective $V_C \ge \min(2, \max(0, 2 - d_C))$ satisfying
\[
  d_C + V_C \ge 2.
\]
Multiply each inequality by the LP weight $x_{p,C}$ and sum over all all-thin configurations of players in $Q$. By item load bounds $\le 1$, the weighted sum of paid parts satisfies
\[
  \sum_{p,C} x_{p,C}\, d_C = \sum_{i \in D} u_i \sum_{p,C \ni i} x_{p,C} \le \sum_{i \in D} u_i \le 2q.
\]
For the weighted sum of local packings, summing the $x_{p,C}$-scaled packing vectors produces a single packing on $G_*$ whose load on any unpaid item $i$ is at most $\sum_{p,C \ni i} x_{p,C}\, c_i \le c_i$; hence it is feasible in $G_*$. By Theorem~\ref{thm:half-rate}, $\sum_{p,C} x_{p,C}\, V_C \le 2\eta(G_*)$. Combining both bounds gives
\[
  2(|Q| - F) \le 2M \le \sum_{p,C} x_{p,C}(d_C + V_C) \le 2q + 2\eta(G_*) \le 2\eta(G_{\mathrm{thin}}[Q]).
\]
Dividing by $2$ and adding $F$ yields $\eta(G[Q]) = F + \eta(G_{\mathrm{thin}}[Q]) \ge |Q|$. Proposition~\ref{prop:eta-props}(5) produces an integral allocation of scaled value $1$, proving $T^* \le 3\,\OPT$.
\end{proof}

\section{First topological separation below three: the Sylvester-limit family}\label{sec:sylvester}

We now prove Theorem~\ref{thm:sylvester}, establishing that on the full graph of labelled minimal bundles the Aharoni--Haxell criterion $\eta(G[Q]) \ge |Q|$ fails on LP-feasible instances (even with $\OPT = T^*$, gap $1$) throughout $(2, R_{\mathrm{Syl}})$.

\subsection{Construction and exact homology}\label{sec:syl-const}

Let $N \ge 2$ be an even integer, and let $(m_1, \dots, m_r)$ be a nonempty finite list of integers $m_\ell \ge 3$ (repetitions allowed) each dividing $N$. Write $L := \sum_{\ell=1}^r N / m_\ell$. Construct a restricted allocation instance as follows:
\begin{itemize}
  \item \emph{Primary players and big items:} Create $N$ primary players $0, \dots, N-1$. Give each primary $p$ two private big thin items of value $a \in [1/2, 1)$. Group primaries into $N/2$ consecutive pairs $\{2j, 2j+1\}$. On the four big items belonging to each pair of primaries, introduce $4$ \emph{cross players} (total $2N$ cross players), one desiring each of the four cross pairs containing one big item from $2j$ and one from $2j+1$.
  \item \emph{Small layers and group players:} For each layer $\ell \in \{1, \dots, r\}$ of size $m_\ell$, give each primary $p$ one fresh small item of value $s_\ell$ satisfying
  \[
    \frac{1}{m_\ell} \le s_\ell < \frac{1}{m_\ell - 1}.
  \]
  Partition these $N$ small items into $N/m_\ell$ consecutive groups of size $m_\ell$. On each group place \emph{two} fresh \emph{group players} (total $2L$ group players), each desiring precisely that $m_\ell$-set among thin items.
  \item \emph{Auxiliary fat pool:} Let $F := 2N + 2L$ be the total number of auxiliary (cross and group) players. Introduce $F$ fat items of value $R := 2a + S$, where $S := \sum_{\ell=1}^r s_\ell$, and let every auxiliary player desire all $F$ fat items. Primary players desire only their own two big items and $r$ small items.
\end{itemize}
Assume the parameters satisfy
\begin{equation}\label{eq:syl-params}
  \frac{1}{2} \le a < 1, \qquad S = \sum_{\ell=1}^r s_\ell < 1, \qquad a + s_\ell \ge 1 \quad (\forall \ell), \qquad 2a + S = R.
\end{equation}

Let us verify the bundle structure and optimality. Because $S < 1$ and $2a \ge 1$ and $a + s_\ell \ge 1$, the minimal bundles of primary $p$ are precisely its one big pair and its $2r$ big-small pairs (call the latter \emph{extra pairs}). Each cross player has one thin pair bundle, and each group player has one thin $m_\ell$-bundle (by $(m_\ell - 1)s_\ell < 1 \le m_\ell s_\ell$). Assigning each primary its entire $(r+2)$-item set (value $R$) and matching the $F$ auxiliary players bijectively to the $F$ fat items (value $R$) gives both a feasible $\CLP(R)$ solution and an integral allocation of value $R$. Since no primary's total desired value exceeds $R$, we have $T^* = \OPT = R$ (integrality gap $1$).

\begin{lemma}[Exact homology of the Sylvester family]\label{lem:syl-eta}
Take the full player set $Q := \cP$ (of size $|Q| = N + F$). The thin subgraph $G_{\mathrm{thin}}$ and full graph $G[Q]$ satisfy
\begin{equation}\label{eq:syl-eta}
  \eta(G_{\mathrm{thin}}) = \frac{N}{2} + L,
  \qquad
  \eta(G[Q]) = F + \frac{N}{2} + L.
\end{equation}
\end{lemma}

\begin{proof}
Because $F \ge 2$, every fat item is desired by all $F \ge 2$ auxiliary players and contributes an isolated $K_F$ clique with $\eta(K_F) = 1$. By Proposition~\ref{prop:eta-props}(2), $\eta(G[Q]) = F + \eta(G_{\mathrm{thin}})$.

Let $G_{\mathrm{core}} \subseteq G_{\mathrm{thin}}$ be the subgraph obtained by deleting all $2rN$ extra pairs. Then $G_{\mathrm{core}}$ is the disjoint union of $N/2$ \emph{big blocks} and $L$ \emph{group cliques}:
\begin{itemize}
  \item Each big block consists of the six differently labelled pairs on four big items (the line graph of $K_4$). Its complement $\overline{H}$ consists of three disjoint edges (the three perfect matchings), so $\eta = 1$.
  \item Each group clique consists of two vertices (the two group players on the same $m_\ell$-set), i.e., $K_2$, so $\eta = 1$.
\end{itemize}

\emph{Lower bound $\eta(G_{\mathrm{thin}}) \ge N/2 + L$.} Apply the vertex inequality~\eqref{eq:vertex-move} recursively to every extra pair until none remain. An extra pair $(p, \{b, s\})$ shares label $p$ with $p$'s big pair (hence is nonadjacent to it) and is disjoint from every other primary's big pair. Thus neither branch of~\eqref{eq:vertex-move} ever removes any primary's big pair. Moreover, because an extra pair uses only a single small item $s$, removing its closed neighborhood destroys at most one group clique. At any leaf of the recursion reached via $b$ closed-neighborhood branches, every one of the $N/2$ big blocks retains both of its primary big pairs (so it is nonempty, contributing $\ge 1$) and at least $L - b$ group cliques survive intact (each contributing $1$), with no edges between distinct blocks or groups. Adding the $b$ units accumulated along the path gives $\eta(G_{\mathrm{thin}}) \ge b + N/2 + (L - b) = N/2 + L$.

\emph{Upper bound $\eta(G_{\mathrm{thin}}) \le N/2 + L$.} We give an explicit nonbounding cycle of size $k := N/2 + L$ (equivalently, note that sending each extra pair to the first vertex of its unique incident group clique and fixing $G_{\mathrm{core}}$ defines a simplicial retraction $I(G_{\mathrm{thin}}) \to I(G_{\mathrm{core}})$). In each big block choose two vertices from distinct matchings (say $u_j, u'_j$) and form the size-$1$ cycle $u_j - u'_j$; in each group clique choose its two vertices $g_t, g'_t$ and form $g_t - g'_t$. Take their tensor product $z$ in fixed block-then-group order. Every face of $z$ is independent and $\partial z = 0$.

Define a linear functional $\varphi$ on oriented independent $k$-faces as follows: on faces picking exactly one vertex per big block and one per group clique (ordered in fixed block-then-group order), set $\varphi(\sigma) := 1$ if in every big block the chosen vertex lies in the $2$-vertex matching containing $u_j$ and in every group clique the chosen vertex is $g_t$, and set $\varphi(\sigma) := 0$ on all other faces (extending alternatingly to other orientations). Clearly $\varphi(z) = 1$. To see that $\varphi(\partial \tau) = 0$ for every independent $(k+1)$-face $\tau$, suppose $\tau$ contains a face $\sigma$ with $\varphi(\sigma) \neq 0$, and let $w$ be the unique vertex in $\tau \setminus \sigma$. Then $w$ cannot be an extra pair, because every group clique is already represented in $\sigma$ by a vertex conflicting with all extra pairs hitting that group. Thus $w$ must lie in $G_{\mathrm{core}}$, and since $\tau$ is independent, $w$ can only be the matching mate of some selected big-block vertex $v \in \sigma$. Both deletions $\tau - v$ and $\tau - w$ lie in the support of $\varphi$ with identical block order and opposite deletion signs, so $\varphi(\partial \tau) = 0$. Hence $z$ does not bound, proving $\eta(G_{\mathrm{thin}}) = N/2 + L$.
\end{proof}

\begin{remark}[Residual thin topological budget]\label{rem:thin-budget}
By Lemma~\ref{lem:syl-eta}, the Aharoni--Haxell inequality $\eta(G[Q]) \ge |Q|$ fails on $Q = \cP$ precisely when $L < N/2$. Notice what budget is defeated: although the full graph has $\eta(G[Q]) = F + N/2 + L$, the $F$ auxiliary fat cliques reserve $F$ units of topology for the $F$ auxiliary players, leaving a \emph{residual thin topological budget} of $\eta(G_{\mathrm{thin}}) = N/2 + L < N$ for the $N$ primary players. In particular, no charging scheme bounded by $\eta(G_{\mathrm{thin}})$---even non-local and arbitrarily coupled across players---can assign a full unit to each primary player. (When $L \ge N/2$, the same vertex-recursion argument shows $\eta(G[Q']) \ge |Q'|$ for every $Q' \subseteq \cP$.)
\end{remark}

\subsection{Concrete witnesses, Sylvester sharpness, and the \texorpdfstring{$\eta = 1$}{eta = 1} boundary}\label{sec:syl-sharp}

To achieve $L < N/2$ we require $\sum_{\ell=1}^r 1/m_\ell < 1/2$, while maximizing the limiting threshold $2 + \sum_{\ell=1}^r 1/(m_\ell - 1)$ as $a \uparrow 1$ and $s_\ell \uparrow 1/(m_\ell - 1)$.

\begin{proof}[Proof of Theorem~\ref{thm:sylvester}]
Recall the Sylvester sequence $r_0 = 2$ and $r_{j+1} = r_j(r_j + 1)$, satisfying the telescoping identity
\[
  \frac{1}{r_j} = \frac{1}{r_j + 1} + \frac{1}{r_{j+1}}.
\]
For any finite prefix $m_j := r_j + 1$ ($0 \le j < r$), we have $\sum_{j=0}^{r-1} \frac{1}{m_j} = \frac{1}{2} - \frac{1}{r_r} < \frac{1}{2}$, and $\sum_{j=0}^{r-1} \frac{1}{m_j - 1} = \sum_{j=0}^{r-1} \frac{1}{r_j} \uparrow R_{\mathrm{Syl}} - 2 < 1$ (indeed $\frac{1}{m-1} \le \frac{3}{2m}$ for $m \ge 3$ gives $\sum \frac{1}{m_j - 1} < \frac{3}{4} < 1$). Choosing $N := 2 \operatorname{lcm}(m_0, \dots, m_{r-1})$ makes every $m_j$ divide $N$ with $L = N(\frac{1}{2} - \frac{1}{r_r}) < \frac{N}{2}$. For any $R \in (2, R_{\mathrm{Syl}})$, pick $r$ large enough that $2 + \sum_{j=0}^{r-1} \frac{1}{r_j} > R$, choose $s_j < \frac{1}{r_j}$ close enough to $\frac{1}{r_j}$ and $a := (R - \sum s_j)/2 < 1$ close enough to $1$ so that~\eqref{eq:syl-params} holds (for thresholds $R$ close to $2$, one may either use $r=1, m_0=3$ or keep the instance constructed at a higher $R' > R$, which remains $\CLP(R)$-feasible with unchanged integral target $1$ and optimum $R'$). Lemma~\ref{lem:syl-eta} then yields $\eta(G_{\mathrm{thin}}) = N/2 + L < N$ and $\eta(G[Q]) = F + N/2 + L < |Q|$.

\emph{Sharpness within uniform layers.} We show by induction on the residual cost budget that for any finite list of integers $m_1, \dots, m_r \ge 3$ with $\sum_{\ell=1}^r \frac{1}{m_\ell} < \frac{1}{r_0} = \frac{1}{2}$, the value limit satisfies $\sum_{\ell=1}^r \frac{1}{m_\ell - 1} < \sum_{j \ge 0} \frac{1}{r_j}$. More generally, suppose a remaining list satisfies $\sum 1/m_\ell < 1/r$ for some integer $r \ge 2$. Then every remaining $m_\ell \ge r + 1$.
\begin{itemize}
  \item If the smallest remaining term equals $r + 1$, peel it off: its value contribution is $1/r$, and the remaining cost is strictly less than $\frac{1}{r} - \frac{1}{r+1} = \frac{1}{r(r+1)}$, so induction applies with $r' := r(r+1)$.
  \item If every remaining term satisfies $m_\ell \ge r + 2$, then $\frac{m_\ell}{m_\ell - 1} \le \frac{r+2}{r+1}$ for all remaining terms, whence
  \[
    \sum \frac{1}{m_\ell - 1} \le \frac{r+2}{r+1} \sum \frac{1}{m_\ell} < \frac{r+2}{r+1}\cdot\frac{1}{r} = \frac{1}{r} + \frac{1}{r(r+1)},
  \]
  which is strictly below the sum of just the next two greedy Sylvester terms.
\end{itemize}
This proves that $R_{\mathrm{Syl}}$ is the exact supremum over all finite lists of uniform layers. After six terms ($r_0, \dots, r_5 = 2, 6, 42, 1806, 3263442, 10650056950806$), the remaining cost is $1/r_6$ and the tail value sum lies in $(0, \frac{3}{2r_6})$, certifying in exact rational arithmetic that $R_{\mathrm{Syl}} \in (2.691030206757,\, 2.691030206758)$. (Notice also that even with nonuniform minimal groups of size $\ge 3$, each group has value $< m/(m-1) \le 3/2$ by~\eqref{eq:larger-cap}, so when $L < N/2$ the average primary tail is strictly below $3/4$, capping any disjoint-tail variant below $11/4 = 2.75$.)

Table~\ref{tab:sylvester} lists the three explicit witnesses verified in \texttt{verify\_santaclaus.py}. For $N = 6$, the $34$-vertex thin graph has independent face counts $(1, 34, 475, 3556, 15744, 43712, 81294)$ through size $6$ and outgoing boundary ranks $(0, 1, 33, 442, 3114, 12630, 31050)$, directly yielding $\widetilde{\beta}_4 = 43712 - 12630 - 31050 = 32$ at size $5$ (and vanishing homology at sizes $0$ through $4$).
\end{proof}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Explicit LP-feasible witnesses violating $\eta(G[Q]) \ge |Q|$ ($\OPT = T^* = R$, gap $1$).}\label{tab:sylvester}
\begin{tabular}{@{}rllrrrc@{}}
\toprule
$N$ & Layer sizes & Threshold $R$ & $L$ & $F$ & $\eta(G_{\mathrm{thin}})$ & $\eta(G[Q])$ vs.\ $|Q|$ \\
\midrule
$6$ & $(3)$ & $2497/1000 = 2.497$ & $2$ & $16$ & $5 < 6$ & $21 < 22$ \\
$42$ & $(3, 7)$ & $5/2$ and $133/50 = 2.66$ & $20$ & $124$ & $41 < 42$ & $165 < 166$ \\
$1806$ & $(3, 7, 43)$ & $269/100 = 2.69$ & $902$ & $5416$ & $1805 < 1806$ & $7221 < 7222$ \\
\bottomrule
\end{tabular}
\end{table}

We close this section with a positive boundary check showing that a single unit of thin topology cannot produce such a failure at $R \ge 2$.

\begin{proposition}[$\eta = 1$ boundary check]\label{prop:eta1}
If the full labelled thin graph $G_{\mathrm{thin}}[Q]$ satisfies $\eta(G_{\mathrm{thin}}[Q]) = 1$ and $R \ge 2$, then the total LP weight of all-thin configurations of players in $Q$ is at most $1$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:eta-props}(1), the complement $\overline{G_{\mathrm{thin}}[Q]}$ is disconnected. All bundles of a single all-thin configuration $C$ share one player label and hence lie in a single connected component of $\overline{G_{\mathrm{thin}}[Q]}$. Let $V$ be any vertex in another component. Then $V$ conflicts with every bundle inside $C$, so $C \setminus V$ contains no bundle and therefore $u(C \setminus V) < 1$. Since $u(C) \ge R \ge 2$, we obtain $u(C \cap V) > 1$, which by minimality of $V$ forces $V \subseteq C$.

If all positive-weight all-thin configurations lie in one component, pick any vertex $V$ from another component: $V \subseteq C$ for all such $C$, so any item $i \in V$ bounds their total LP weight by $1$. Otherwise pick two distinct represented components $\mathcal{K}_1, \mathcal{K}_2$. Choose a bundle $V_1$ inside a positive configuration of $\mathcal{K}_1$; then $V_1$ is contained in every positive configuration outside $\mathcal{K}_1$, and in particular in some configuration $C_2$ of $\mathcal{K}_2$. The identical item set $V_1$ with $C_2$'s label is a vertex of $\mathcal{K}_2$, so it is likewise contained in every positive configuration of $\mathcal{K}_1$. Thus every item $i \in V_1$ belongs to every positive all-thin configuration, bounding their total LP weight by $1$.
\end{proof}

\section{Obstruction to boosted local receipts arbitrarily close to three}\label{sec:nogo}

We now prove Theorem~\ref{thm:nogo}, showing that arbitrary-legal-history local-receipt proofs cannot improve upon $3$, even when armed with boosted terminal capacities, boosted larger-bundle rates, or arbitrary finite price schedules.

\subsection{The stop-forced rate ceiling}\label{sec:rate-ceiling}

\begin{proof}[Proof of Theorem~\ref{thm:nogo}(1)]
Fix $s \in (2/5, 1/2)$, and consider nine items arranged in three disjoint rows of three items each, all of value $s$. Create $30$ players: three row players (each desiring one row) and $27$ transversal players (one for each transversal picking one item per row). Because $2s < 1 < 3s$, every row and transversal is a minimal triple. Give all $30$ players access to a common pool of $30$ fat items of value $R$, so the instance is LP-feasible (and integrally solvable).

In the thin graph, keep only the complete bipartite cut $K_{3,27}$ between the $3$ rows and $27$ transversals; deleting all interior edges is legal because the two sides remain disconnected in $\overline{H}$, maintaining $\eta = 1$. At the resulting $K_{3,27}$, deleting any single edge raises $\eta$, and every explosion clears the entire graph. Any cover $U$ hitting all $30$ vertices must contain a full row (else picking one uncovered item from each row yields an uncovered transversal) plus at least one item from each of the other two rows; thus $|U| \ge 5$ (attained by $5$ items). At any price function $p(s) \ge s$, the minimum cover costs at least $5s > 2$, so $K_{3,27}$ is a stop.

Packing the three disjoint rows at weight $c(s)$ each is feasible and yields doubled objective $3\rho(s)c(s)$. Therefore any universal upper bound of $2\eta(G) = 2$ on stops forces $3\rho(s)c(s) \le 2$, proving~\eqref{eq:rate-ceiling}. At $s = 499/1000$, combining a $4/3$ capacity boost ($c(s) = 4s/3$) with a $4/3$ larger-bundle rate ($\rho(s) = 4/3$) gives $3(4/3)^2 s = 998/375 > 2$, whereas either boost alone gives $4s = 499/250 < 2$. Note also that taking $s \uparrow 1/2$ satisfies any fixed surplus requirement $u(v) \ge 1 + e$ ($e < 1/2$) on larger vertices.
\end{proof}

\subsection{The 79-thin-vertex instance and legal reduction to five cuts}\label{sec:79-vtx}

Fix $t \in (0, 1/1000]$, and choose parameters
\begin{equation}\label{eq:79-params}
  s := \frac{1}{2} - t, \qquad H := 1 - t, \qquad \frac{1}{2} < y < \frac{1}{2} + t, \qquad \frac{1}{2} - 3t \le j \le s.
\end{equation}
Given any threshold $R < 3$, choose $t$ small enough that $3 - 5t \ge R$.

Construct two disjoint identical \emph{wings} (copies $0$ and $1$). In a single wing:
\begin{itemize}
  \item One \emph{primary player} desires five items: $f$ of value $H$, and $a, b, c, d$ each of value $s$. Since $H + s > 1$ and $2s < 1 < 3s$, its minimal bundles are precisely the four pairs $\{f, a\}, \{f, b\}, \{f, c\}, \{f, d\}$ and the four triples on $\{a, b, c, d\}$. Its total desired value is $H + 4s = 3 - 5t$.
  \item One auxiliary player desires the dummy pair $\{f, e\}$, where $e$ is a fresh item of value $H$.
  \item Two \emph{blocks}: block~1 has core $\{a, b\}$ (with complementary primary items $\{m, n\} = \{c, d\}$), and block~2 has core $\{c, d\}$ (with $\{m, n\} = \{a, b\}$). Each block introduces fresh private items: one item $J$ of value $j$, a pair $Y$ of two items of value $y$, and a triple $D$ of three items of value $s$. Define the two sides of the block:
  \begin{align*}
    L &:= \bigl\{ X := \{r, l, J\},\; Y,\; D,\; \{r, l, m\},\; \{r, l, n\} \bigr\},\\
    B &:= \bigl\{ \{i, h, k\} : i \in \{r, l\},\; h \in Y,\; k \in D \bigr\},
  \end{align*}
  where $\{r, l\}$ is the block's core. The final two vertices of $L$ are the primary player's two triples containing $\{r, l\}$; each of the other $3 + 12 = 15$ vertices in $L \cup B$ gets its own auxiliary player desiring solely that set. Because $s + y < 1$, $2y > 1$, and $2s + j \ge \frac{3}{2} - 5t > 1$, every listed set is minimal, and every pair $(u, w) \in L \times B$ shares an item with distinct labels.
\end{itemize}
Each wing has $32$ players ($1$ primary, $31$ auxiliaries) and $39$ thin vertices ($8$ primary, $31$ auxiliary). Finally, connect the two wings by one \emph{center player} desiring the pair $v := \{f_0, f_1\}$. This gives $2 \cdot 39 + 1 = 79$ thin vertices on $2$ primary and $63$ auxiliary players. Give all $63$ auxiliary players access to a common pool of $63$ fat items of value $3 - 5t$. Both primaries take their entire sets and the $63$ auxiliaries take distinct fat items, realizing $T^* = \OPT = 3 - 5t$ (integrality gap $1$). Take $Q := \cP$.

\begin{lemma}[Exact $\eta = 5$ along legal edge reduction]\label{lem:eta5}
Let $G_{\mathrm{cut}}$ be the subgraph of $G_{\mathrm{thin}}$ retaining solely the four block cuts $L \times B$ ($4 \times K_{5,12}$) and the center cut between $v = \{f_0, f_1\}$ and its $10$ neighbors ($K_{1,10}$). Every intermediate graph $G'$ with $G_{\mathrm{cut}} \subseteq G' \subseteq G_{\mathrm{thin}}$ satisfies $\eta(G') = 5$. Consequently, deleting all excess edges of $G_{\mathrm{thin}}$ in any order is legal and reaches the five disjoint cuts $4 K_{5,12} \sqcup K_{1,10}$.
\end{lemma}

\begin{proof}
Because $N_{G'}[v]$ always consists of $v$ and its $10$ fixed neighbors (the $8$ primary $f$-pairs and $2$ dummy pairs $f_i e_i$), removing $N[v]$ separates the two wings into two isomorphic $34$-vertex cores $C_0, C_1$. We claim $\eta(C_i) = 2$:
\begin{itemize}
  \item \emph{Lower bound $\eta(C_i) \ge 2$:} Apply the vertex inequality~\eqref{eq:vertex-move} recursively to the four primary triples in $C_i$. Because the $Y$ and $D$ vertices of both blocks are disjoint from all four primary triples, they survive at every leaf, and no edges remain between the two blocks. Thus each leaf has two nonempty disjoint factors, giving $\eta \ge 2$.
  \item \emph{Upper bound $\eta(C_i) \le 2$:} Pick one right-side vertex $B_1$ in block~1 and one $B_2$ in block~2, and form the size-$2$ cycle $(B_1 - Y_1) \otimes (B_2 - Y_2)$ (all four cross-block pairs are independent). Define a cochain $\psi$ on oriented size-$2$ faces that evaluates to $+1$ on every ordered pair $(w_1, w_2)$ with $w_1$ in the right side of block~1 and $w_2$ in the right side of block~2, and $0$ elsewhere. Clearly $\psi$ evaluates to $1$ on the cycle. Any independent size-$3$ extension $\tau$ of a supported pair $(w_1, w_2)$ must add a third right-side vertex (since the entire left side $L$ of both blocks conflicts with $w_1$ or $w_2$ in $G_{\mathrm{cut}}$); the two deletions removing a vertex from the repeated block have opposite signs and identical values under $\psi$, so $\psi(\partial \tau) = 0$.
\end{itemize}
Hence $\eta(G' - N[v]) = \eta(C_0) + \eta(C_1) = 4$.

Next, removing only $v$ disconnects $G' - v$ into the two $39$-vertex wings $W_0, W_1$. We claim $\eta(W_i) \ge 3$: apply~\eqref{eq:vertex-move} first to the four primary $f$-pairs. Along the branch where all four are deleted (never choosing a closed neighborhood), the dummy pair $fe$ becomes isolated, giving $\eta = \infty$. Along every other branch, at least one closed-neighborhood move earns $+1$, and then processing the remaining primary triples as before leaves two nonempty disjoint blocks (plus possibly an isolated $fe$), contributing at least $2$ more. Thus $\eta(W_i) \ge 3$, giving $\eta(G' - v) \ge 6$. By the equality criterion of Proposition~\ref{prop:eta-props}(3) ($k = 4$, $\eta(G' - v) \ge k + 2 = 6$), we conclude $\eta(G') = 5$.
\end{proof}

After reaching $G_{\mathrm{cut}} = 4 K_{5,12} \sqcup K_{1,10}$, no single edge deletion is legal and every explosion clears its entire cut (and the same remains true after any subset of cuts has been cleared).

\subsection{Private covers, linear schedules, and fixed finite price lists}\label{sec:two-outcomes}

\begin{proof}[Proof of Theorem~\ref{thm:nogo}(2) and~(3)]
First reduce legally to $G_{\mathrm{cut}}$ (Lemma~\ref{lem:eta5}), incurring zero paid items. For any price function $p$ depending only on item value, write $x := p(s)$, $\beta := p(y)$, and $w := p(j)$. In each of the four blocks, the private auxiliary requirements $X, Y, D, B$ live on item sets that are pairwise disjoint \emph{across} blocks. Within one block, hitting all $12$ triples of $B$ requires taking either both core items $\{r, l\}$, or all of $Y$, or all of $D$ (otherwise picking one uncovered item from each part yields an uncovered triple of $B$). Completing each choice to also hit $X, Y, D$ gives the exact minimum private cover cost of a block:
\begin{equation}\label{eq:priv-min}
  M(p) := \min\bigl\{3x + \beta,\; 2\beta + x + \min(x, w),\; 3x + \beta + \min(x, w)\bigr\}.
\end{equation}
On the center cut $K_{1,10}$, hitting the two disjoint dummy pairs $f_0 e_0, f_1 e_1$ (private to the center cut) costs at least $2p(H)$, attained by $\{f_0, f_1\}$, which clears the entire center cut. Consequently, if $M(p) > 2$, then either $2p(H) \le 2$---in which case we explode the center cut alone first and reach a stop on the four remaining blocks---or $2p(H) > 2$, in which case even combining the center cut with blocks cannot make any batch affordable, so we are already at a stop.

\emph{Proof of~(2): Arbitrary linear schedules.} Set
\[
  y := \frac{1}{2} + \frac{t}{2}, \qquad j := 2s - y = \frac{1}{2} - \frac{5t}{2}
\]
(both strictly within~\eqref{eq:79-params}). For any linear pricing phase $p(u) = \min(1, \lambda u)$ or $p(u) = \lambda u$ with $1 \le \lambda \le 4/3$, the small/middle prices are uncapped, so $w = 2x - \beta < x < \beta$ and~\eqref{eq:priv-min} evaluates to $M(p) = 3x + \beta = 2\beta + x + w = \lambda(3s + y) = \lambda(2 - \frac{5}{2}t)$. For $\lambda > 4/3$, monotonicity from $\lambda = 4/3$ keeps $M(p) > 2$. Follow the center rule above (clearing the center cut alone whenever $2p(H) \le 2$). Given any finite sequence of linear phases, exactly one of two outcomes occurs:
\begin{enumerate}
  \item \emph{The four blocks survive to the final stop.} If the center cut was cleared, each primary has paid credit at most $p(H) \le 1$; if the center cut remains, all surviving pairs of each primary use $f$ (giving pair weight at most $1$ and no triangle). In either case, summing the four small-item capacity constraints on the four surviving primary triples bounds their total weight by $4c(s)/3$ (even ignoring pair loads). By~\eqref{eq:rate-ceiling}, the primary's local receipt is at most
  \[
    1 + \rho(s)\cdot\frac{4c(s)}{3} \le 1 + \frac{8}{9} = \frac{17}{9} < 2.
  \]
  (At $t = 1/1000$, $\lambda = 4/3$, $\rho = 1$, the exact receipt after paying $1$ for $f$ is $1 + \frac{998}{1125} = \frac{2123}{1125} < 2$, attained by weight $c(s)/3$ on each triple.)
  \item \emph{Some phase makes the blocks affordable ($M(p) \le 2$).} At the first such phase, $3x + \beta \le 2$ and $\beta > x$ force $x < 1/2$. In each wing, clear both blocks together in a single $2$-explosion batch: cover block~1 by both core items $\{a, b\}$, one item of $Y_1$, and one item of $D_1$; cover block~2 by both items of $Y_2$, one item of $D_2$, and $J_2$. Because both primary triples of block~2 contain an item from $\{a, b\}$, every vertex of both blocks is hit. The cover cost is $(3x + \beta) + (2\beta + x + w) = 2M(p) \le 4$, so the batch is affordable (even at equality $M(p) = 2$). Only two small items $\{a, b\}$ of the primary are paid; the remaining pair $\{c, d\}$ does not reach $1$. As in Outcome~1, item $f$ can contribute at most $1$ via payment or surviving pairs, so the primary's local receipt is at most $1 + 2x < 2$. (Clear the center cut separately whenever affordable.)
\end{enumerate}
For instance, at $t = 1/1000$ ($R = 599/200$), the exact linear transition is $\lambda = 800/799$, where Outcome~2 yields receipt $1 + \frac{3992}{3995} < 2$, while at $\lambda = 101/100$ and all higher factors the blocks stay (Outcome~1). Notice further that for any fixed $\lambda > 1$ and sufficiently small $t$, capped pricing gives $p(H) = 1$ and $M(p) > 2$; covering the center cut at cost $2$ forces $\{f_0, f_1\}$ uniquely, and even redistributing that entire explosion budget arbitrarily between the two primaries fails because each requires at least $2 - 8/9 = 10/9$ from the step.

\emph{Proof of~(3): Fixed finite list of price functions.} Fix any finite list $p_1, \dots, p_r$ with $p_k(u) \ge u$, and set $j := s$ (so $w = x$ in every phase). For each $k \in \{1, \dots, r\}$, define the right-hand infimum
\[
  d_k := \lim_{\varepsilon \downarrow 0} \inf_{1/2 < z < 1/2 + \varepsilon} p_k(z) \ge \frac{1}{2},
\]
which exists in $[1/2, \infty]$ by monotonicity. Choose $t \in (0, 1/1000]$ small enough that $3 - 5t \ge R$ and, simultaneously for every $k$ with $d_k > 1/2$, we have $p_k(z) > 1/2 + 3t$ for all $z \in (1/2, 1/2 + t)$. For every phase with $d_k > 1/2$, since $w = x \ge s = 1/2 - t$,~\eqref{eq:priv-min} gives $M(p_k) > 2$; the same holds in any phase with $p_k(s) \ge 1/2$ because $\beta \ge y > 1/2$.

If no phase has both $d_k = 1/2$ and $p_k(s) < 1/2$, pick any $y \in (1/2, 1/2 + t)$ and Outcome~1 holds throughout. Otherwise let $k^*$ be the first phase with $d_{k^*} = 1/2$ and $x^* := p_{k^*}(s) < 1/2$, and choose $y \in (1/2, 1/2 + t)$ before running the schedule so that $\beta^* := p_{k^*}(y) < 1 - x^*$ (possible since $1 - x^* > 1/2 = d_{k^*}$). Every earlier phase still satisfies $M(p_k) > 2$, while at phase $k^*$ we have $3x^* + \beta^* < 1 + 2x^* < 2$ and $2\beta^* + 2x^* < 2$, so the exact two-block cover of Outcome~2 is affordable and yields receipt at most $1 + 2x^* < 2$.
\end{proof}

\section{Partial capped-\texorpdfstring{$4/3$}{4/3} capacity boosts and counterexamples}\label{sec:boosts}

We now prove Theorem~\ref{thm:boosts}. Recall the capped boosted capacities~\eqref{eq:capped-cap}: for $1 \le \lambda \le 4/3$,
\[
  c_i^{(\lambda)} = \begin{cases}
    \min(1, \lambda u_i) & \text{if } i \text{ lies in a present larger vertex of } G,\\
    1 & \text{otherwise.}
  \end{cases}
\]

\subsection{Weighted simplicial Hodge Laplacian and the no-triangle boost}\label{sec:hodge}

\begin{lemma}[Weighted simplicial Hodge bound]\label{lem:hodge}
Let $G$ be a finite graph with finite $\eta(G)$ whose vertices $v \in V(G)$ correspond to nonempty sets $S_v$ such that every edge $vw \in E(G)$ satisfies $S_v \cap S_w \neq \varnothing$. For any vertex weights $z_v \ge 0$, define item loads $L_i := \sum_{v : i \in S_v} z_v$. If
\begin{equation}\label{eq:hodge-hyp}
  \sum_{i \in S_v} L_i \le D \qquad \text{for every } v \in V(G),
\end{equation}
then $\sum_{v \in V(G)} z_v \le D\,\eta(G)$.
\end{lemma}

\begin{proof}
If $V(G) = \varnothing$, both sides are $0$. Assume $k := \eta(G) \ge 1$. By replacing $z_v$ with $z_v + \varepsilon$ ($\varepsilon > 0$), taking $D_\varepsilon := \max_v \sum_{i \in S_v} L_i^{(\varepsilon)}$, and letting $\varepsilon \downarrow 0$, we may assume $z_v > 0$ for every $v \in V(G)$.

Equip the augmented chain space $\widetilde{C}_*(\Delta(V(G)))$ of the full simplex on $V(G)$ with the inner product in which sorted faces form an orthonormal basis. Define the weighted boundary $d$ by multiplying the deletion of vertex $v$ by $\sqrt{z_v}$. Because multiplying each face $F$ by $\prod_{v \in F} \sqrt{z_v} > 0$ conjugates $d$ to the ordinary boundary $\partial$, the complex $(\widetilde{C}_*(I(G)), d)$ has the exact same homology dimensions as $(\widetilde{C}_*(I(G)), \partial)$. Let $d^*$ be the adjoint of $d$ on $\widetilde{C}_*(\Delta(V(G)))$, which inserts each absent vertex $v$ with its orientation sign and factor $\sqrt{z_v}$. Direct expansion on the full simplex gives the combinatorial Hodge identity
\begin{equation}\label{eq:hodge-id}
  d d^* + d^* d = \Bigl(\sum_{v \in V(G)} z_v\Bigr) I,
\end{equation}
because adding and deleting distinct vertices $u \neq v$ swaps relative index parity and cancels in opposite orders, while adding-then-deleting ($v \notin F$) or deleting-then-adding ($v \in F$) the same vertex $v$ occurs once with factor $z_v$.

Since $\widetilde{H}_{k-1}(I(G);\RR) \neq 0$, take a nonbounding $d$-cycle of size $k$ in $I(G)$, subtract its orthogonal projection onto $\im(d|_{\widetilde{C}_k(I(G))})$, and normalize to obtain a unit vector $f \in \widetilde{C}_{k-1}(I(G))$ satisfying $df = 0$ and $(d^* f)(\tau) = 0$ for every independent $(k+1)$-face $\tau$. Extend $f$ by zero to $\widetilde{C}_{k-1}(\Delta(V(G)))$; taking the inner product of~\eqref{eq:hodge-id} with $f$ yields
\[
  \sum_{v \in V(G)} z_v = \|d^* f\|^2 = \sum_{\substack{\tau \subseteq V(G)\\ |\tau| = k+1,\; \tau \notin I(G)}} (d^* f)(\tau)^2.
\]
Partition the dependent $(k+1)$-sets $\tau$ into two classes according to the number of edges of $G$ induced inside $\tau$:

\emph{Class 1: $\tau$ induces exactly one edge $vw \in E(G)$.} Then $\sigma := \tau \setminus \{v, w\}$ is an independent $(k-1)$-face, and both $v, w$ belong to $I_\sigma := \{u \notin \sigma : u \text{ is nonadjacent to } \sigma\}$. Writing $x_u := f(u \ast \sigma)$ with prefix orientation, only deleting $v$ or $w$ from $\tau$ gives an independent face, so $(d^* f)(\tau)^2 = (\sqrt{z_w}\, x_v - \sqrt{z_v}\, x_w)^2$. Set $M_{vw} := |S_v \cap S_w|$; since every edge has $M_{vw} \ge 1$ and $M_{vw} \ge 0$ everywhere, summing over all $\tau$ in Class~1 with fixed $\sigma$ gives
\begin{align*}
  \sum_{\substack{vw \in E(G)\\ v, w \in I_\sigma}} (\sqrt{z_w}\, x_v - \sqrt{z_v}\, x_w)^2
  &\le \frac{1}{2} \sum_{v, w \in I_\sigma} M_{vw}\, (\sqrt{z_w}\, x_v - \sqrt{z_v}\, x_w)^2 \\
  &= \sum_{v \in I_\sigma} x_v^2 \sum_{w \in I_\sigma} M_{vw} z_w
     - \sum_i \Bigl(\sum_{\substack{v \in I_\sigma\\ i \in S_v}} \sqrt{z_v}\, x_v\Bigr)^2 \\
  &\le \sum_{v \in I_\sigma} x_v^2 \sum_{w \in I_\sigma} M_{vw} z_w.
\end{align*}
Summing over all independent $(k-1)$-faces $\sigma$ indexes each independent $k$-face $F$ and $v \in F$ once (with $\sigma = F - v$ and $x_v^2 = f(F)^2$), yielding $\sum_F f(F)^2 \sum_{v \in F} \sum_{w \in I_{F-v}} M_{vw} z_w$.

\emph{Class 2: $\tau$ induces at least two edges of $G$.} At most one vertex $w \in \tau$ can be incident to every internal edge of $\tau$ (two such vertices would force only one edge between them). Thus $(d^* f)(\tau)^2$ is nonzero only when $\tau = F \cup \{w\}$ for a unique independent $k$-face $F$ and a vertex $w \notin F$ having at least two neighbors in $F$, in which case $(d^* f)(\tau)^2 = z_w f(F)^2$. Because $w$ has at least two neighbors in $F$, it retains at least one neighbor in $F - v$ for \emph{every} $v \in F$, so $w \notin I_{F-v}$ for every $v \in F$. Choose one neighbor $v \in F$ of $w$ and charge $z_w f(F)^2 \le M_{vw} z_w f(F)^2$ to the triple $(F, v, w)$. Each triple $(F, v, w)$ uniquely determines $\tau = F \cup \{w\}$ and is disjoint from all triples $(F, v, w)$ with $w \in I_{F-v}$ used in Class~1.

Combining Class~1 and Class~2 gives
\[
  \sum_{v \in V(G)} z_v
  \le \sum_F f(F)^2 \sum_{v \in F} \sum_{w \in V(G)} M_{vw} z_w
  = \sum_F f(F)^2 \sum_{v \in F} \sum_{i \in S_v} L_i
  \le k D \|f\|^2 = D\,\eta(G). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boosts}(1) and~(2)]
(1) Given a packing with $A = 0$ at capped boosted capacities $c_i^{(\lambda)}$ ($1 \le \lambda \le 4/3$), assign each pair vertex weight $p_e$ and each larger vertex weight $z_v$ in Lemma~\ref{lem:hodge} (with $S_v$ equal to the vertex's item set). Every item load satisfies $L_i \le c_i^{(\lambda)}$. Because $c_i^{(\lambda)} \le 1$ for \emph{every} item, every pair vertex $e$ satisfies $\sum_{i\in e} L_i \le 1 + 1 = 2$. Every larger vertex $v$ of size $m \ge 3$ satisfies
\[
  \sum_{i \in v} L_i \le \sum_{i \in v} \lambda u_i \le \frac{4}{3}\, u(v) < \frac{4}{3}\cdot\frac{m}{m-1} \le 2.
\]
Hence~\eqref{eq:hodge-hyp} holds at \emph{every} vertex of $G$ with $D = 2$, and Lemma~\ref{lem:hodge} yields $P + Z \le 2\eta(G)$. (Moreover, if $G$ contains \emph{no pair vertices at all}, then scaling larger weights by $4/3$ at original capacities $c_i = u_i$ still gives $\sum_{i\in v} \frac{4}{3} L_i \le \frac{4}{3} u(v) < 2$ at every vertex $v \in V(G)$, proving $\frac{4}{3} Z \le 2\eta(G)$ on pair-free graphs.)

(2) Assume $Z = 0$ at capped boosted capacities $c_i^{(\lambda)}$ ($1 \le \lambda \le 4/3$). We induct on the number of present larger vertices in $G$. If $G$ has no larger vertices, then every item has capacity $1$ and Theorem~\ref{thm:half-rate} yields $P + 2A \le 2\eta(G)$. Otherwise pick any larger vertex $v \in V(G)$ (which carries weight $z_v = 0$). By~\eqref{eq:vertex-move}, $\eta(G) \ge \min\{\eta(G - v),\, 1 + \eta(G - N[v])\}$.
\begin{itemize}
  \item Removing $v$ alone preserves every pair and triangle column, and because $c_i^{(\lambda)} = \min(1, \lambda u_i) \le 1$, removing $v$ can only \emph{increase} capacities (from $\min(1, \lambda u_i)$ to $1$ if $v$ was the last larger vertex containing $i$). By induction, $P + 2A \le 2\eta(G - v)$.
  \item Removing $N[v]$ and applying the triangle-to-pair conversion of Lemma~\ref{lem:batch-loss}(1) with cover $U := v$ yields a feasible packing on $G - N[v]$ (again, capped capacities only increase) whose loss in $P + 2A$ is at most $\sum_{i \in v} c_i^{(\lambda)} \le \frac{4}{3} u(v) < 2$. By induction, $P + 2A < 2 + 2\eta(G - N[v])$.
\end{itemize}
Combining both branches with~\eqref{eq:vertex-move} gives $P + 2A \le 2\eta(G)$.
\end{proof}

\subsection{Exact counterexamples to omitting the unit cap or permitting zero-weight pairs}\label{sec:counterexamples}

\begin{proof}[Proof of Theorem~\ref{thm:boosts}(3) and~(4)]
(3) \emph{Five-vertex counterexample to uncapped $4/3$ scaling.} Define eight items with values
\[
  u_a = u_b = \frac{9}{10}, \qquad u_c = u_d = \frac{1}{2}, \qquad u_x = u_y = u_z = u_w = \frac{3}{50}.
\]
Take five distinct players desiring respectively $ab, ac, bd, axy, bzw$, with all different-label intersection edges. Each triple has value $51/50$ and largest proper subset $24/25 < 1$, so all five sets are minimal bundles. Because $ab$ meets every other vertex, $ab$ is isolated in $\overline{G}$, hence $\eta(G) = 1$.

If one omits the cap at $1$ and sets capacities $\frac{4}{3} u_i$ on nonunits, then $a$ and $b$ receive capacity $\frac{4}{3}\cdot\frac{9}{10} = \frac{6}{5}$, while $c$ and $d$ remain unit (capacity $1$). Setting
\[
  p_{ac} = p_{bd} = 1, \qquad p_{ab} = \frac{1}{5}, \qquad A = Z = 0
\]
respects every uncapped capacity (loads are $6/5$ on $a, b$, $1$ on $c, d$, and $0$ on $x, y, z, w$), yet achieves
\[
  P = \frac{11}{5} > 2 = 2\eta(G),
\]
simultaneously refuting both~(1) and~(2) without the unit cap. (In the Hodge bound, the load sum at $ab$ reaches $12/5 > 2$; in the vertex-move induction, deleting $axy$ drops the uncapped capacity of $a$ from $6/5$ down to $1$, breaking monotonicity.) Under the capped capacities~\eqref{eq:capped-cap}, $c_a^{(4/3)} = c_b^{(4/3)} = 1$ and both optima equal $2$.

(4) \emph{Nine-vertex counterexample to $(4/3)Z \le 2\eta(G)$ at original capacities.} Take two central items $a, b$ of value $7/9$, and for each $h \in \{a, b\}$ and $r \in \{1, 2, 3, 4\}$ introduce two fresh items $x_{hr}, y_{hr}$ of value $7/36$. Create nine distinct players desiring respectively
\[
  C := \{a, b\}, \qquad V_{hr} := \{h, x_{hr}, y_{hr}\} \quad (h \in \{a, b\},\; 1 \le r \le 4),
\]
with all different-label intersection edges. The pair $C$ is minimal ($14/9 > 1$), and each triple $V_{hr}$ has value $7/6$ with largest proper subset $35/36 < 1$, so these are precisely the nine thin vertices. Every item is nonunit.

In the conflict graph $G$, the pair $C$ is adjacent to all eight triples, while the four triples meeting $a$ form a $K_4$ disjoint from the $K_4$ of four triples meeting $b$. Thus $\overline{G}$ consists of the isolated point $C$ plus $K_{4,4}$, whence $\eta(G) = 1$ (explicitly, the face counts through size $2$ are $(1, 9, 16)$ with incoming ranks $(1, 7, 0)$, giving $\widetilde{\beta}_0 = 1$ at size $1$). Assign weights
\[
  p_C := 0, \qquad z_{V_{hr}} := \frac{7}{36} \quad (\forall h, r), \qquad A := 0.
\]
Every original capacity holds with equality: $L_a = L_b = 4 \cdot \frac{7}{36} = \frac{7}{9} = u_a = u_b$, and $L_{x_{hr}} = L_{y_{hr}} = \frac{7}{36}$. Yet
\[
  P = A = 0, \qquad Z = 8 \cdot \frac{7}{36} = \frac{14}{9}, \qquad \frac{4}{3} Z = \frac{56}{27} = 2 + \frac{2}{27} > 2 = 2\eta(G).
\]
Notice exactly why the Hodge proof stops before this claim: after rescaling larger weights by $4/3$, the load sum at every triple $V_{hr}$ is $(4/3)(7/6) = 14/9 \le 2$, but hypothesis~\eqref{eq:hodge-hyp} must hold at \emph{every} vertex of $G$, including the zero-weight pair $C$, where the rescaled load sum is $(4/3)(7/9 + 7/9) = 56/27 > 2$. Dropping $C$ is invalid because $G - C = K_4 \sqcup K_4$ raises $\eta$ from $1$ to $2$. Under capped boosted capacities $c_i^{(4/3)}$, by contrast, $c_a^{(4/3)} = c_b^{(4/3)} = 1$ caps $Z$ at $2$ (attained by weight $1/4 \le 7/27$ on each triple).
\end{proof}

\begin{remark}[Status of the general mixed capped-$4/3$ inequality]\label{rem:mixed-open}
Whether $P + 2A + Z \le 2\eta(G)$ holds under capped capacities $c_i^{(4/3)}$ when triangles and larger weights are \emph{both} positive remains open. Two structural obstructions prevent combining the proofs of Theorem~\ref{thm:boosts}(1)--(2) directly: splitting one triangle (load $3$) into pair weights summing to $2$ would require load $4$, and the proper-subset test of Section~\ref{sec:half-rate} fails under capped $4/3$ capacities (for the minimal triple $(9/10, 3/50, 3/50)$, the two-item proper subset has capped boosted capacity $1 + \frac{4}{3}\cdot\frac{3}{50} = 27/25 > 1$). Nonetheless, exact rational testing across $3{,}263$ mixed graphs, $273$ cuts and grids, and $300$ sampled graphs found zero violations of $P + 2A + Z \le 2\eta(G)$ at capped $4/3$ capacities (Appendix~\ref{app:repro}).
\end{remark}

\section{Exact special regimes and failure of greedy big-pair priority}\label{sec:regimes}

We prove Theorem~\ref{thm:regimes}, collecting three regimes with exact sub-$3$ integrality gaps and the counterexample ruling out irrevocable maximum-cardinality big-pair priority.

\begin{proof}[Proof of Theorem~\ref{thm:regimes}]
(1) \emph{No fat items, arbitrary thin values ($R = 2$).} Scale item values by $2/T^*$ so $\CLP(2)$ is feasible with unit player sums and every item has $u_i < 1$. For each player $p \in \cP$ and item $i \in R_p$, let $x_{p,i} := \sum_{C \ni i} x_{p,C}$ be the LP marginal fraction of item $i$ received by $p$; then $\sum_{p} x_{p,i} \le 1$ for every $i$ and $\sum_{i \in R_p} u_i x_{p,i} \ge 2$. Since every $u_i < 1$, the total fractional length $L_p := \sum_{i \in R_p} x_{p,i} > 2$, so $k_p := \lfloor L_p \rfloor \ge 2$.

Order the items of $R_p$ by nonincreasing value $u_i$ and lay out intervals of lengths $x_{p,i}$ consecutively along $[0, L_p]$. Cut $[0, L_p]$ at the integers $1, 2, \dots, k_p$ to form $k_p$ full unit-length \emph{slots} $I_{p,1}, \dots, I_{p,k_p}$ plus a final (possibly empty) remainder slot $I_{p,k_p+1}$ of length $L_p - k_p < 1$. Form a bipartite graph between all full slots $\{(p, s) : p \in \cP,\, 1 \le s \le k_p\}$ and all items $\cI$, placing an edge whenever item $i$ overlaps slot $(p, s)$ in positive length $w_{(p,s), i} > 0$. Every full slot has incident weight sum $1$, and every item $i$ has incident weight sum $\sum_{p,s} w_{(p,s), i} \le \sum_p x_{p,i} \le 1$. By Hall's marriage theorem (proved cleanly by augmenting paths from a maximum matching: the fractional weights certify $|N(W)| \ge |W|$ for every subset $W$ of full slots), there is a matching assigning every full slot $(p, s)$ a distinct item $i_{p,s}$ overlapping it.

Because items are ordered by nonincreasing value, the matched item $i_{p,s}$ in slot $s$ has value at least the value density at every point of slot $s + 1$, and slot $s + 1$ has length at most $1$ (including $s = k_p$). Writing $V_{p,s}$ for the fractional value inside slot $s$, we have $u_{i_{p,s}} \ge V_{p,s+1}$ for all $1 \le s \le k_p$. Summing over $s = 1, \dots, k_p$ yields
\[
  \sum_{s=1}^{k_p} u_{i_{p,s}} \ge \sum_{s=2}^{k_p+1} V_{p,s} = \sum_{i \in R_p} u_i x_{p,i} - V_{p,1} > 2 - 1 = 1,
\]
since $V_{p,1} < 1$ (every item has $u_i < 1$). Thus every player receives disjoint items of scaled value $> 1$, proving $T^* \le 2\,\OPT$.

(2) \emph{Arbitrary fat items, all thin items $\ge 1/2$ ($R = 2$).} Scale by $2/T^*$ so $\CLP(2)$ is feasible and every thin item satisfies $u_i \in [1/2, 1)$. Fix $Q \subseteq \cP$ with $\eta(G[Q]) < \infty$, and let $F$ be the number of desired fat items of $Q$. Every all-thin configuration $C$ has $u(C) \ge 2$; since any two thin items sum to $< 2$, $C$ contains at least three thin items, and every pair among them reaches $1$. Thus $C$ contains a triangle of its player's label. Give one triangle inside each all-thin configuration $C$ weight $x_{p,C}$. Because no larger thin bundle exists, every thin item has capacity $1$ in $G_{\mathrm{thin}}[Q]$, so this triangle packing is feasible with $A \ge M \ge |Q| - F$. By Theorem~\ref{thm:half-rate}, $2A \le 2\eta(G_{\mathrm{thin}}[Q])$, whence $\eta(G[Q]) = F + \eta(G_{\mathrm{thin}}[Q]) \ge |Q|$. Proposition~\ref{prop:eta-props}(5) gives $T^* \le 2\,\OPT$.

(3) \emph{Arbitrary fat items, single thin range $[1/k, 1/(k-1))$ ($k \ge 3$).} Set $R_k := 3 - \frac{1}{k-1}$, and scale by $R_k / T^*$ so $\CLP(R_k)$ is feasible and every thin item lies in $[1/k, 1/(k-1))$. Then the minimal thin bundles are precisely the $k$-sets of desired thin items, and every all-thin configuration $C$ contains at least $3(k-1)$ items (since $(3k - 4)\cdot\frac{1}{k-1} = R_k$ is a strict upper bound on any $(3k-4)$-set).

Fix $Q \subseteq \cP$ with $\eta(G[Q]) < \infty$, and let $F$ be its fat count. On $G_{\mathrm{thin}}[Q]$, run a cardinality-priced reduction phase: exhaust legal edge deletions and legal batches of $q > 0$ explosions admitting a cover of at most $2q(k-1)$ newly paid items (reusing previously paid items for free). Let $G_*$ be the resulting stop after $q$ explosions, with paid set $D$ of size $|D| \le 2q(k-1)$. Every surviving edge of $G_*$ is explodable, and adjacent $k$-sets share only one item (two shared items give a union of size $\le 2k - 2$, paying in one step).

We claim no player $p \in Q$ has a set $S$ of $k + 1$ unpaid desired thin items at $G_*$. Suppose otherwise. Pick a $k$-subset $v \subseteq S$ and an incident neighbor $w$ of $v$ in $G_*$ (exists since $\eta(G_*) < \infty$). Explode $vw$ (union size $2k - 1$).
\begin{itemize}
  \item If $|w \cap S| \ge 2$, choose a $k$-subset $T \subseteq S$ containing two items of $w \cap S$. Since $w$ meets $v$ only once, $T \neq v$; $T$ shares label $p$ with $v$ and shares two items with $w$, so $T$ survives by single intersection.
  \item If $|w \cap S| \le 1$, then $T := S \setminus w$ has size $k$ (or contains a $k$-subset), avoids $w$, shares label $p$ with $v$, and shares at least $k - 1 \ge 2$ items with $v$, so $T$ survives.
\end{itemize}
In either case, forcing an explosion at the surviving $T$ covers at most $(2k - 1) + (k - 2) + (k - 1) = 4(k - 1)$ items in $2$ steps, contradicting the stop.

Thus every all-thin configuration $C$ has at most $k$ unpaid items, hence at least $3(k-1) - k = 2(k-1) - 1$ paid items. If $|C \cap D| \ge 2(k-1)$, credit each paid item $\frac{1}{2(k-1)}$ to get receipt $\ge 1$. Otherwise $|C \cap D| = 2(k-1) - 1$, leaving exactly $k$ unpaid items forming a surviving $k$-vertex $v_C$ in $G_*$; credit the paid items $\frac{2(k-1)-1}{2(k-1)}$ and assign $v_C$ the remaining demand $\frac{1}{2(k-1)}$.

Let $W$ be the total LP weight of all-thin configurations of the second kind. To bound $\frac{W}{2(k-1)}$ by $\eta(G_*)$, pick any $\varepsilon \in (0, \frac{1}{k(k-1)})$ and assign every thin item of $G_*$ the \emph{artificial value} $\alpha := \frac{1}{k-1} - \varepsilon \in (\frac{1}{k}, \frac{1}{k-1})$. The family of minimal bundles (all $k$-sets) and hence the graph $G_*$ are completely unchanged. Place weight $\alpha x_{p,C}$ on each surviving vertex $v_C$ (summing if vertices coincide). By the LP item load bounds $\le 1$, every item load is at most $\alpha$, which is feasible for $G_*$ under artificial capacities $\alpha$. Applying Theorem~\ref{thm:half-rate} to $G_*$ with artificial values yields $\alpha W \le 2\eta(G_*)$. Letting $\varepsilon \downarrow 0$ gives $\frac{W}{2(k-1)} \le \eta(G_*)$. Summing paid and surviving credits weighted by $x_{p,C}$ yields
\[
  |Q| - F \le M \le \frac{|D|}{2(k-1)} + \frac{W}{2(k-1)} \le q + \eta(G_*) \le \eta(G_{\mathrm{thin}}[Q]),
\]
so $\eta(G[Q]) = F + \eta(G_{\mathrm{thin}}[Q]) \ge |Q|$, proving $T^* \le (3 - \frac{1}{k-1})\OPT$.

(4) \emph{Failure of irrevocable maximum-cardinality big-pair priority.} Fix any $R \in (2, 3)$ and set $a := R/3 \in (2/3, 1)$. Create four players: player~$0$ desires solely three big items $b_1, b_2, b_3$ of value $a$; for each $i \in \{1, 2, 3\}$, player~$i$ desires $b_i$, one private big item $b'_i$ of value $a$, and seven private small items each of value $R/7 < 1/2$. Giving player~$0$ $\{b_1, b_2, b_3\}$ and each player~$i \ge 1$ its seven small items achieves value $R$ integrally, so $T^* = \OPT = R$. Under either big-item cutoff $1/2$ or $2/3$, the big items are precisely $\{b_1, b_2, b_3, b'_1, b'_2, b'_3\}$. Assigning players~$1, 2, 3$ the disjoint big pairs $\{b_i, b'_i\}$ serves $3$ players; conversely, serving player~$0$ by any pair $\{b_i, b_j\}$ disables two of the other three players' big pairs, leaving at most $2$ players served in total. Thus the \emph{unique} maximum-cardinality big-pair matching serves players~$1, 2, 3$ and exhausts all items desired by player~$0$.
\end{proof}

\appendix
\section{Reproducibility, exact verifier, Lean 4 formalization, and open problems}\label{app:repro}

\subsection{Standalone exact-arithmetic verifier (\texttt{verify\_santaclaus.py})}

All finite theorems, homology computations, local-packing case checks, and counterexamples in this paper are independently verified by the accompanying Python~3.9+ script \texttt{verify\_santaclaus.py} (standard library only, zero floating-point numbers, exact arbitrary-precision integers and \texttt{fractions.Fraction}, rejecting \texttt{-O} via \texttt{if not \_\_debug\_\_}). Running
\begin{verbatim}
python3 -B verify_santaclaus.py
\end{verbatim}
completes in under six seconds and checks:
\begin{enumerate}
  \item \emph{Homology engine and weighted Hodge Laplacian:} Exact boundary rank over $\QQ$ on all $1{,}100$ labelled simple graphs with $0 \le n \le 5$ vertices, confirming the empty graph, isolated cones, the vertex inequality and equality criterion, the edge deletion-or-explosion dichotomy, the full-simplex Hodge identity~\eqref{eq:hodge-id}, and the harmonic decomposition (Class~1 Gram bound and Class~2 distinct charges) across exact, repeated-intersection, and zero-weight inputs.
  \item \emph{Exact primal-dual simplex packing verifier and sharp counterexamples:} Integer-tableau simplex with Bland's rule certifying primal feasibility, dual feasibility, nonnegativity, and zero duality gap; the $9$-vertex zero-weight-pair counterexample ($P = A = 0$, $Z = 14/9$, $\frac{4}{3}Z = 56/27 > 2\eta = 2$, exact counts $(1,9,16)$ and ranks $(1,7,0)$); the $5$-vertex uncapped counterexample ($P = 11/5 > 2\eta = 2$ vs.\ capped optimum $2$); and $K_4$ pair sharpness ($\eta = 1$, $P = 2$, cover $27/10$).
  \item \emph{Near-three local-receipt obstructions:} The $30$-vertex $3\times 3$ row-and-transversal stop ($\eta = 1$, all $81$ single-edge deletions raise $\eta$, minimum cover $5s = 499/200 > 2$, simultaneous $4/3$ boosts $998/375 > 2$); the $79$-thin-vertex instance at $t \in \{1/1000, 1/5000, 10^{-10}\}$, checking exact wing counts $(1, 39, 449, 1683)$ and ranks $(0, 1, 38, 411)$, core counts $(1, 34, 301, 552)$ and ranks $(0, 1, 33, 264)$ ($\widetilde{\beta}_1 = 4$), all $172$ excess-edge deletions in one wing confirming $\eta = 5$ throughout, all single-edge deletions on the reduced cuts, private and joint covers, receipt $2123/1125 < 2$ at $\lambda = 4/3$, exact transition $\lambda = 800/799$ with receipt $1 + 3992/3995 < 2$, and the half-price plateau schedule.
  \item \emph{Sylvester separation family:} Full boundary-rank computation for $N = 6$ ($\widetilde{\beta}_4 = 32$, $\eta(G[Q]) = 21 < 22$, explicit cycle and cochain check on all $81{,}294$ independent $6$-faces); structural retraction and assignment certificates for $N = 42$ ($165 < 166$) and $N = 1806$ ($R = 269/100$, $7221 < 7222$); negative controls at layer cost $1/2$ and invalid endpoints; and exact rational enclosure of $R_{\mathrm{Syl}} \in (2.691030206757,\, 2.691030206758)$.
  \item \emph{Local-packing grid, algebraic identities, special regimes, and mixed stress tests:} Exhaustive verification of all $1{,}716$ nondecreasing multisets of up to $6$ positive eighths exercising all $12$ branches of Section~\ref{sec:local} (plus the $K_4$ completeness-necessity witness); all tight-row counting identities for $m = 3, \dots, 100$; special regimes ($\eta = 1$ boundary, fractional slots at $R = 2$, single thin ranges, greedy priority failure); classical triangle systems (Pasch, Fano, Petersen, cyclic triples, and the $15$-line $3$-regular girth-$\ge 8$ system with counts $(1, 45, 810, 7590, 40500)$ and ranks $(0, 1, 44, 766, 6824, 33676)$, proving $\eta \ge 5$); and $3{,}263$ mixed graphs, $273$ cuts/grids, and $300$ sampled graphs across $\eta \in \{1, 2, 3\}$.
\end{enumerate}

\subsection{Companion Lean 4.36.0 formalization (\texttt{lean4/})}

The complete proof of Theorem~\ref{thm:gap3}, Theorem~\ref{thm:half-rate}, Theorem~\ref{thm:boosts}(1)--(2), and Theorem~\ref{thm:regimes}(2) is formalized end-to-end in Lean~4.36.0 with Mathlib (\texttt{rev v4.36.0}), spanning 17 source files and 5{,}516 lines with zero \texttt{sorry}, \texttt{admit}, \texttt{axiom}, or \texttt{native\_decide}. The standalone audit script \texttt{lean4/verify\_lean.sh} performs a forbidden-token scan, a zero-warning cold build (\texttt{lake --wfail build}, 4{,}028 jobs, $\approx 20\text{ s}$), a polymorphic signature and \texttt{\#print axioms} check (\texttt{-DwarningAsError=true}) confirming dependence exclusively on the three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}, and independent kernel replay via \texttt{lake env leanchecker} (verified also under \texttt{--fresh}). The seven verified public statements are:
\begin{itemize}\raggedright
  \item \texttt{santa\_claus\_clp\_gap\_three} (Theorem~\ref{thm:gap3}: $\CLP(T) \implies \OPT \ge T/3$ for all $T \in \RR$);
  \item \texttt{half\_rate\_packing} and \texttt{half\_rate\_packing\_withTop} (Theorem~\ref{thm:half-rate}: $P + 2A + Z \le 2\eta(G)$);
  \item \texttt{exact\_value\_stop\_local\_packing} (Proposition~\ref{prop:local}: local packing $\ge \min(2, \max(0, u(S) - 1))$ at any exact-value stop);
  \item \texttt{partial\_boost\_no\_triangles} (Theorem~\ref{thm:boosts}(1): capped-$4/3$ $P + Z \le 2\eta(G)$);
  \item \texttt{partial\_boost\_no\_larger} (Theorem~\ref{thm:boosts}(2): capped-$4/3$ $P + 2A \le 2\eta(G)$);
  \item \texttt{santa\_claus\_all\_thin\_half\_gap\_two} (Theorem~\ref{thm:regimes}(2): all thin $\ge 1/2 \implies \OPT \ge T/2$ for all $T \in \RR$).
\end{itemize}

\subsection{Open problems}

Four natural questions stand out from the landscape established here:
\begin{enumerate}
  \item \emph{The topological window $[R_{\mathrm{Syl}}, 3)$:} Does the Aharoni--Haxell criterion $\eta(G[Q]) \ge |Q|$ on the full labelled minimal-bundle graph hold for all $\CLP(R)$-feasible instances at some $R \in [2.691030206758,\, 3)$, or can nonuniform/coupled constructions push the separation all the way to $3$?
  \item \emph{Breaking $3$ for the configuration-LP integrality gap:} Theorem~\ref{thm:nogo} rules out arbitrary-legal-history local-receipt proofs below $3$. Achieving $T^* \le (3 - \varepsilon)\,\OPT$ requires either move-selection rules tied to global structure, non-local terminal credit, or a non-topological rounding method bridging the gap toward the lower bound $2$~\cite{ChanTangWu2018}.
  \item \emph{General mixed capped-$4/3$ packing:} Does $P + 2A + Z \le 2\eta(G)$ hold under capped boosted capacities $c_i^{(4/3)}$ when both triangles ($A > 0$) and larger bundles ($Z > 0$) are present simultaneously?
  \item \emph{Constructive algorithms below $4$:} Turning topological integrality-gap bounds into polynomial-time rounding algorithms achieving ratio strictly below $4$ (improving the quasi-polynomial $19/5 + \varepsilon$ bound of~\cite{Correia2026qptas}) remains open.
\end{enumerate}

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}